\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=28mm]{geometry}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\ct}{\operatorname{ct}}
\newcommand{\sh}{\operatorname{sh}}
\newcommand{\Drel}{\mathcal D}
\newcommand{\Erel}{\mathcal E}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\negnum}{neg}
\newcommand{\B}{\mathcal B}
\newcommand{\A}{\mathcal A}
\allowdisplaybreaks
\usepackage{tikz,booktabs}
\usepackage[hidelinks,bookmarksnumbered,pdfauthor={Yifeng Zhang},pdftitle={Domino Insertion and Kazhdan-Lusztig Molecules in Types B and D}]{hyperref}
\definecolor{ink}{RGB}{39,53,69}
\definecolor{tealpath}{RGB}{0,102,106}
\definecolor{rustpath}{RGB}{154,69,22}
\newcommand{\RS}{P_{\mathrm{RS}}}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\Sw}{\mathsf S}
\newcommand{\SDT}{\operatorname{SDT}}
\newcommand{\SE}{\operatorname{SE}}
\newcommand{\MMT}{\operatorname{MMT}}
\newcommand{\Brel}{\mathcal B_{+}}
\newcommand{\Wrel}{\mathcal B_{=}}

\title{Domino Insertion and Kazhdan--Lusztig Molecules\\ in Types $B$ and $D$}
\author{Yifeng Zhang\\
School of Mathematical Sciences\\
South China Normal University\\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A Kazhdan--Lusztig molecule is a connected component of the graph obtained by keeping only bidirectional edges.
In type $B$ the sign change and adjacent transpositions have separate weights, and their relative size determines which of these edges occur.
We classify left molecules in types $B$ and $D$ by insertion and compute the intersections of the two type $B$ chamber partitions.
For the smaller sign weight we show that unrestricted first sign changes organize the insertion fibres into Boolean cubes, determine all possible dimensions and factor the generating function for negative letters.
\end{abstract}

\section{Introduction}\label{sec:intro}

Kazhdan and Lusztig \cite{KazhdanLusztig1979} encode multiplication in the
Hecke algebra of a Coxeter group by a directed graph. In the left graph a
strongly connected component is a \emph{left cell}. Keep just the edges
traversable in both directions. The resulting connected components, called
\emph{left molecules}, refine the cells. At equal parameters these components
are the coplactic classes of Hohlweg \cite[\S3.1]{Hohlweg}. In type $B$
each left cell is one such class, whereas already in type $D_4$ a left
cell can split into two \cite[Example~3.8]{Hohlweg},
\cite[Figure~8]{Johnson}.

In type $A$, Robinson--Schensted insertion relates the cell problem to Knuth
equivalence and dual equivalence
\cite{Schensted1961,Knuth1970,Schutzenberger1977,Haiman1992}.
Stembridge's work on admissible $W$-graphs gives a broader setting for the
distinction between cells and molecules \cite{Stembridge2008,StembridgeNotes}.
Chmutov classified the molecules of admissible graphs in type $A$ and Nguyen
established the corresponding result for cells \cite{Chmutov2015,Nguyen}.
Restrictions on word operations also arise in Gelfand graphs and their insertion
algorithms \cite{MZClassical,MZInsertion,Zhang2024}.
The underlying graphs matter here. For instance, the insertion tests
of \cite[Theorems~5.2, 6.5 and 7.7]{Zhang2024} concern Gelfand graphs.
We work with the graph of the regular representation.

The study of cells in the classical groups grew out of the description
of primitive ideals by Barbasch and Vogan \cite{BarbaschVogan} and
Garfinkle \cite{Garfinkle1990,GII,Garfinkle1993}. A domino tableau
records a sequence of additions of two adjacent squares. Its initial
staircase determines its rank. Moving through a cycle replaces certain
dominoes simultaneously, and an open cycle changes the boundary.
For type $D$, the operators at a branch of the Dynkin diagram play
a special role \cite{GarfinkleVogan,Johnson}. The classification in
\cite[Theorem~4.5.2]{PMG} permits additional operators on four-node
subdiagrams. The smaller set of moves available to a molecule motivates
the connectivity problem studied here.

In type $B$, weights can be assigned separately to the first sign change and to
adjacent transpositions \cite{Lusztig2003}. The asymptotic cell theory of
Bonnaf\'e and Iancu \cite{BonnafeIancu2003} and Bonnaf\'e \cite{Bonnafe2006}
uses pairs of ordinary tableaux. Bonnaf\'e, Geck, Iancu and Lam proposed a
description of cells using domino insertion of varying rank
\cite{BonnafeGeckIancuLam2010}. For $b/a=1/2,3/2$, with $b$ the sign weight and $a$ the adjacent weight, their
description follows from Lusztig's fixed-point construction
\cite{Lusztig1983}, \cite[Theorem~3.14]{BonnafeGeckIancuLam2010}.
Howse \cite{Howse} and Howse and Pietraho \cite{HowsePietraho}
study the transition out of the asymptotic range. Tang's
Theorem~1.1 \cite{Tang} gives the fixed-rank and adjacent-rank
descriptions of the cell relations. Our comparison with cells
uses only the two half-integral cases above and the equal-parameter
theorem. The graph of bidirectional edges has just two open
chambers, $b<a$ and $b>a$, with wall $b=a$.

Pietraho described changes of rank, the corresponding equivalence
relations and their representation theory
\cite{PietrahoRelation2010,PietrahoCells2008,PietrahoKnuth2009,PietrahoModules}.
Ta\c{s}k\i n \cite{Taskin2012} gave word relations for a fixed
insertion tableau. When $b<a$, even words with identical insertion
tableaux can belong to different molecules. The missing information
lies in the recording tableau, which lists the successive shapes.
To compare the chambers we use Sch\"utzenberger evacuation and the
folding of ordinary insertion \cite{Schutzenberger1977,vanLeeuwen1996}.
The growth rules of Shimozono and White and Lam \cite{SW,Lam} describe
the same operations on pairs of domino tableaux.

For a pair of tableaux, the open cycles on the two sides can be
grouped so that the two boundaries change together. McGovern
\cite[Lemma~3.1]{McGovern} used these extended cycles to count
intersections of cells. See also the corrections in
\cite{McGovernErrata}. The effect of changing the first sign is
given in \cite[Lemma~4.3.7]{PMG}. We use the noncrossing matchings
of diagram algebras \cite{BSI,BS} to decide which of the extended
cycles can be reached by the restricted word operations. The
color-to-spin identity \cite{SW,Lam} then counts individual negative
letters, a statistic finer than the parity in sign identities such as
\cite{PietrahoSign}. In the theorem below the equal-weight label
uses the cycle theorem of Garfinkle and Pietraho
\cite[Theorems~3.8--3.10]{PietrahoKnuth2009}.

\begin{theorem}[Molecules and their intersections]\label{thm:main}
Let $x=w^{-1}$ for a signed permutation $w$ of $n\geq1$
letters. In type $B$ take both weights positive, with $a$ formal
when $n=1$. In type $D_n$ take $n\geq4$ and an even number of negative
letters. Let $K$ be an ordinary Knuth move, interchanging adjacent
entries of a consecutive triple when the remaining entry lies between them.
Let $J$ negate the first letter, $F$ be its restriction to
$|x_1|>|x_2|$, and $\Sw$ exchange the first two letters when their
signs differ. Ignore moves requiring absent letters. Brackets mean equivalence generated by the moves.
Write $\RS$ for ordinary row insertion, $0x$ for $x$ prefixed by
zero and $(P,Q)$ for rank-zero domino insertion and recording.
Let $\Sp_0$ select the unique special tableau in the class under
non-core open cycles with odd content fixed. Special means that
each pair of successive row lengths in positions $2i-1,2i$ is
equal or consists of two even numbers, allowing zero parts.
In the graph on recording tableaux, join the two recordings of
any pair of words differing by $K$ or $F$. Let $\sigma(Q)$ be
the first tableau of the component of $Q$ in a fixed order.

For a shape $\lambda$ put a bead at each integer $\lambda_i-i$
and group sites into blocks $\{2j,2j+1\}$. Mark every block with
a single bead and color it by the parity of that bead. Each
domino addition moves one bead by two places. Draw a path by
connecting the two changing marks at every step and continuing
the other marks unchanged. The paths pair the final marks by
noncrossing arcs. Superimpose the matchings for $P$ and $Q$,
retaining both copies of each common arc. An alternating circuit
is \emph{active} if it contains a recording arc enclosed by no
other recording arc. In every active circuit whose least point
has color one, switch the parity of all its bead moves to obtain
the pair $(P_*,Q_*)$.

Two elements lie in the same left molecule exactly when their
inverse words are equivalent in the indicated relation, or,
equivalently, when the displayed labels agree.
\[
\begin{array}{lll}
\toprule
\text{Group and weights}&\text{Relation}&\text{Label}\\
\midrule
 B_n,\ b>a&\Brel=\langle K,\Sw\rangle&\RS(0x)\\
 B_n,\ b=a&\Wrel=\langle K,\Sw,F\rangle&\Sp_0(P)\\
 B_n,\ 0<b<a&\Erel=\langle K,F\rangle&(P,\sigma(Q))\\
 D_n,\ n\ge4&\Drel=\langle K,J\rangle\text{ on even endpoints}
   &(P_*,\sigma(Q_*))\\
\bottomrule
\end{array}
\]
For all signed words $x,y$ on the same absolute alphabet,
\[
 x\mathrel{\Erel}y\quad\Longleftrightarrow\quad
 x\mathrel{\Drel}y\ \text{and}\ P(x)=P(y).
\]
Before restricting to even words, in a full $\Drel$-class $X$, partition the words into fibres of
constant $P$ and join distinct fibres related by a single $J$.
This graph is a Boolean cube. Its vertices are subsets of the
active circuits, with adjacency given by changing one circuit.
If there are $k$ active circuits, the $2^k$ fibres have distinct
shapes and equal size $m$. The even words give, after inversion,
a type $D_n$ molecule of size $2^{k-1}m$ for $n\ge4$.

Let $\negnum(x)$ count the negative entries of $x$, and let $X_\varnothing$
be the fibre with all active circuits oriented as in $(P_*,Q_*)$. Then
\[
 \sum_{x\in X} z^{\negnum(x)}
     =(1+z)^k\sum_{x\in X_\varnothing}z^{\negnum(x)}.
\]
For words with $n\ge1$ letters the possible positive dimensions are exactly
$1,\ldots,\lfloor\sqrt n\rfloor$. Dimension zero occurs exactly for even $n$.

For right molecules use the words themselves. For the order
specified in Section~\ref{sec:labels}, the four labels admit
recursive insertion. In type $B$ the
bidirectional edges are constant in each open chamber. Their
union is the wall edge set. In each chamber, the joint components
for left and right moves are Cartesian products with the two
kinds of molecules as coordinate fibres. Join molecules from
opposite chambers when they meet and weight each edge by the
intersection size. Each connected component corresponds to one
wall molecule, whose size is its total edge weight.
\end{theorem}

Section~\ref{sec:pre} fixes the Hecke algebra and tableau conventions.
Section~\ref{sec:edges} derives the edge criterion and the two labels for $b\ge a$.
Section~\ref{sec:local} interprets the word operations on domino tableaux.
Sections~\ref{sec:shuffle} and~\ref{sec:normal} separate the outer intervals
and determine which paths can carry the first letter.
Section~\ref{sec:class} proves the cube and insertion-fibre assertions.
Section~\ref{sec:labels} constructs the canonical labels and gives the molecule
sizes. Section~\ref{sec:statistics} proves the factorization and the sharp
dimension bound. Section~\ref{sec:branch} gives the recursive insertion
rules and a recurrence for the distribution of negative entries.
Section~\ref{sec:fold} derives the rectangles and the weighted incidence
formula by comparing domino insertion in ranks zero and one.

\section{Preliminary}\label{sec:pre}
\subsection{Signed words and the four relations}\label{sec:words}
We now specify the word conventions. For $n\geq1$ let $W_n$ be the group of permutations of
$\{\pm1,\ldots,\pm n\}$ commuting with negation, with $(xy)(i)=x(y(i))$. Write $x=x_1\cdots
x_n$ with $x_i=x(i)$, in the usual order on the integers. The subgroup $W_n^+$ consists of the
words with an even number of negative letters. We use $W_n$ for type $B_n$ and $W_n^+$ for
type $D_n$ with $n\geq4$. We call a signed word \emph{even} when it belongs to $W_n^+$ and
\emph{odd} otherwise. For left molecules the input word is $x=w^{-1}$. In type $B$ let
$b>0$ be the weight of the first sign change and $a>0$ the common weight of the adjacent
transpositions. For $n=1$ the second weight is a formal parameter and all three type $B$ graphs have
singleton components. Type $D$ has equal weights.

For $p<q<r$ an ordinary Knuth move $K$ replaces a consecutive triple by its partner in
\[
 p r q\longleftrightarrow r p q,\qquad q p r\longleftrightarrow q r p .
\]
Write $K_i$ when the triple starts at position $i$.
Let $J$ negate $x_1$, let $F$ be the restriction of $J$ to $|x_1|>|x_2|$, and let $\Sw$
interchange $x_1,x_2$ when $x_1x_2<0$. A move requiring absent letters is disabled. Angle
brackets denote the equivalence relation generated by the indicated moves. Put
\[
 \Brel=\langle K,\Sw\rangle,\qquad \Wrel=\langle K,\Sw,F\rangle,\qquad
 \Erel=\langle K,F\rangle,\qquad \Drel=\langle K,J\rangle .
\]
Write $\negnum(x)=|\{i:x_i<0\}|$. A restriction of $\Drel$ to even
words imposes a condition on the endpoints only. Intermediate
words may be odd. An \emph{insertion fibre} consists of the words
in a specified set having one fixed insertion tableau. The
\emph{wall} is the equality $b=a$, and a \emph{chamber} is one of
the two strict inequalities. Right molecules are obtained by
inverting the words of a left molecule.
\subsection{Length and the Kazhdan--Lusztig basis}
The simple generators are $s_i$ for $1\le i<n$ together with $t$ in type $B$ or $u$ in type
$D$. On the right, $s_i$ exchanges positions $i,i+1$, $t$ negates the first letter and
$u=ts_1t$. The length $\ell(w)$ is the smallest number of simple factors of $w$. We write
$wr<w$ for a right descent, meaning $\ell(wr)<\ell(w)$, and $wr>w$ for an ascent.

On the standard coordinate vectors set $w(e_i)=\operatorname{sgn}(w_i)e_{|w_i|}$.
Take as positive roots $e_j\pm e_i$ for $i<j$, together with $e_i$ in type $B$. For the
generators $s_i,t,u$ the simple roots are $e_{i+1}-e_i,e_1,e_1+e_2$, respectively. The sign of
a root is the sign of its coefficient at the largest index. Thus the descent tests are
\[
 ws_i<w\iff w_i>w_{i+1},\qquad
 wt<w\iff w_1<0,\qquad wu<w\iff w_1+w_2<0 .
\]
Indeed, each simple generator permutes the positive roots other than its own and negates its
own root. The number of positive roots sent negative therefore changes by one, decreasing
precisely in the indicated cases. A word with no such decrease is increasing. Its first entry
is positive in type $B$, and in type $D$ it cannot have two negative entries and has even
parity. Thus it is the identity. Induction proves that the root count equals length.

Let $L$ assign the positive weights above, equal on conjugate generators. Use the group ring
$\mathbb Z[\Gamma]$ of the totally ordered additive group generated by the weights, with basis
$v^\gamma$ and $v^\gamma v^\delta=v^{\gamma+\delta}$. The negative part is the span of
$v^\gamma$ with $\gamma<0$. We use the normalization of the Hecke algebra in
\cite{Lusztig2003}.
The generators $H_s$ satisfy the braid relations and
$H_s^2=1+(v^{L(s)}-v^{-L(s)})H_s$ for each simple reflection $s$. In the standard basis, with $H_w$
the product along a reduced expression, the multiplication convention is
\[
 H_wH_s=H_{ws}+\mathbf{1}_{\ell(ws)<\ell(w)}
                (v^{L(s)}-v^{-L(s)})H_w .
\]
The bar is the ring involution given by $\overline{v^c}=v^{-c}$ and $\overline{H_s}=H_s^{-1}$.
A self-dual element is one fixed by bar.
The Kazhdan--Lusztig element $C_w$ is self-dual and equals $H_w$ plus a combination of $H_d$
for $\ell(d)<\ell(w)$ with coefficients in the negative part.
Existence and uniqueness follow from
\cite[Theorem~5.2]{Lusztig2003} for integral weights and the
ordered-group formulation of \cite[\S5]{BonnafeIancu2003}.
In particular $C_s=H_s+v^{-L(s)}$.
For a basis vector $U$, let $[U]h$ denote its coefficient in $h$.
On inverse words we draw $x\to y$ for $x\ne y$ if $[C_y]C_xC_s\ne0$ for some simple generator
$s$. The two directions may use different generators.
The anti-involution $H_x\mapsto H_{x^{-1}}$ commutes with bar and preserves length, hence
takes $C_x$ to $C_{x^{-1}}$. It exchanges right and left multiplication, justifying our
convention on inverse words.
We recall the part of the multiplication formula that detects the two
directions of an edge. Use the Bruhat order, in which $y\leq w$
means that a reduced expression for $y$ occurs as a subword of one
for $w$. Put $P^*_{y,w}=[H_y]C_w$. In the right-handed form of
\cite[\S\S5.3--5.4, (M1)--(M2)]{BonnafeIancu2003},
\[
 C_w C_s =
 \begin{cases}
   (v^{L(s)}+v^{-L(s)}) C_w & ws<w,\\
   C_{ws}+\displaystyle\sum_{ys<y<w} M^s_{y,w} C_y & ws>w .
 \end{cases}
\]
Each $M^s_{y,w}$ is bar invariant. Modulo the negative part it is
congruent to
\[
 v^{L(s)}P^*_{y,w}-
       \sum_{y<z<w,\ zs<z}P^*_{y,z}M^s_{z,w}.
\]
The recurrence for $P^*$ in the same reference gives
$P^*_{w,ws}=v^{-L(s)}$ when $w<ws$. The formulas apply in the
ordered group ring used here.

\subsection{Young diagrams and ordinary insertion}\label{sec:ordinary}
A partition $\lambda$ is a weakly decreasing sequence of nonnegative integers with finite sum
$|\lambda|$. Write $\lambda\vdash m$ if $|\lambda|=m$. Its diagram has cells $(r,c)$ with $1\le c\le\lambda_r$ in row $r\ge1$, with rows
counted downwards. The content is $\ct(r,c)=c-r$. An addable or removable cell is one whose
addition or deletion leaves a diagram. A removable cell is also called a corner. An ordinary
standard tableau on a finite ordered alphabet uses each letter once and increases strictly
along rows and columns. On $m$ cells the default alphabet is $\{1,\ldots,m\}$. Write $\sh(T)$
for shape.

We recall the ordinary correspondence for words of distinct letters
\cite{Schensted1961,Knuth1970,Schutzenberger1977,vanLeeuwen1996}.
Insert the letters from left to right, beginning with the empty diagram. In the first row
replace the leftmost entry larger than the incoming letter and send the displaced entry to the
next row by the same rule. If there is no larger entry, append the letter and stop. The
resulting tableau is $\RS$ and the recording tableau $Q_{\mathrm{RS}}$ labels each new square
by its time of creation. The map to pairs of standard tableaux of the same shape, on the input
alphabet and the time alphabet respectively, is bijective. To recover the last letter, delete
from the insertion tableau the corner at the position of the final label in the recording
tableau. Carry the displaced entry upwards, replacing in each preceding row the rightmost
smaller entry and carrying that entry onwards. The entry ejected above the first row is the
final letter of the word.

We use two forms of the classical Knuth and dual equivalence theorems
\cite{Knuth1970,Haiman1992,MZInsertion}. Words have the same ordinary insertion tableau
exactly when they are connected by ordinary Knuth moves. At fixed insertion tableau, after
replacing letters by their ranks, the operation on positions $i,i+1,i+2$ corresponds to
elementary dual equivalence $D_{i+1}$ on the recording tableau \cite[equation~(2.1) and
Theorem~2.3(a)]{MZInsertion}. Read the rows from bottom to top, each from left to right. The
operation fixes the tableau if $i+1$ lies between $i$ and $i+2$ in this order, and otherwise
interchanges $i+1$ with the farther of the two. In particular, if the content of $i$ lies
strictly between those of $i+1$ and $i+2$, this move interchanges $i+1$ and $i+2$. For three
consecutive labels the reading order agrees with increasing content, since two cells in strict
northwest and southeast position would require at least two intervening labels.

\begin{lemma}\label{lem:corner}
If $X,Y$ are distinct corners of $\lambda$, then $\lambda\setminus\{X,Y\}$ has a corner with
content strictly between their contents.
\end{lemma}
\begin{proof}
Write $X=(r,c)$ and $Y=(s,d)$ with $r>s$, so $c<d$.
In the remaining diagram choose a maximal cell weakly southeast of $(s,c)$ in the
coordinatewise order. It is a corner with row at most $r-1$ and column at most $d-1$. Its
content is therefore at least $c-r+1$ and at most $d-s-1$.
\end{proof}

\subsection{Domino tableaux and their two runners}\label{sec:abacus}
A domino consists of two cells sharing a side. A domino addition is legal if the enlarged
shape is a partition. A standard domino tableau of rank $r\in\{0,1\}$
and size $n$ is a chain of partitions starting at the core
$\delta_0=\varnothing$ or $\delta_1=(1)$, respectively, adding one
domino at each of $n$ steps. The two squares added at step $i$ receive
label $i$, and a core square receives label zero. Write $\SDT_r(\lambda)$
for the set of such tableaux of shape $\lambda$. Unless the rank is
specified, it is zero. We call a shape obtainable from the empty core a
domino shape. The following runner conventions are for rank zero.

For a partition $\lambda$ put
\[
 \mathcal B(\lambda)=\{\lambda_r-r:r\geq 1\},\qquad
 I_j=\{2j,2j+1\}\quad (j\in\mathbb Z).
\]
A site in $\mathcal B(\lambda)$ carries a bead.  Write $B_j$ for the
number of beads in $I_j$, and call the parity $e$ of a site its runner.
Initially $B_j=2$ for $j<0$ and $B_j=0$ for $j\geq0$.

An addition of a domino is a jump from an occupied site $q-2$ to a
vacant site $q$.  Indeed, if $q-1$ is vacant, the bead advances two
places without passing another bead, increasing one row by two.
If $q-1$ is occupied, the two consecutive row parameters
$(q-1,q-2)$ become $(q,q-1)$, increasing two equal rows by one.
These alternatives also give the converse.  The two new contents are
$q-1,q$, so that $q$ is the larger content.  Recording these jumps
in label order gives the \emph{quotient word}.  A letter
$q=2j+e$, $e\in\{0,1\}$, moves one bead on runner $e$ across gap $j$
from block $j-1$ to block $j$.  On each runner the rescaled sites
$(q-e)/2$ give an ordinary partition abacus starting at the empty
partition.  The move adds the cell of content $j$ on that runner.
Thus the word determines the tableau, and equality of the two final
runner diagrams determines equality of the final domino shape.

More explicitly, list the rescaled occupied sites on runner $e$ in decreasing order as
$p_1^e,p_2^e,\ldots$. The runner diagram $\alpha_e$ has parts $\alpha^e_i=p_i^e+i$. The
initial sites are $-1,-2,\ldots$ on each runner. A jump increases one rescaled site by one
without passing the next site, exactly the rule for adding a corner of content $j$. We call a
quotient word \emph{legal} if all its successive jumps are possible starting with the empty
shape. In particular legal words are precisely the interleavings of the two orders of cell
addition. In examples we often give a tableau by its quotient word.

Transposition reflects the complement of the bead set by $p\mapsto-1-p$. This holds for the
empty shape. Adding an ordinary cell of content $d$ moves $d-1$ to $d$, so the reflected
complement moves $-d-1$ to $-d$, as required for the transposed cell. Consequently
transposition sends a domino letter $q$ to $1-q$ and block $j$ to $-1-j$, exchanging beads and
holes and interchanging runners.

\subsection{Rank-zero domino insertion}\label{sec:growth}
Place a mark of sign $\operatorname{sgn}(x(i))$ in row $i$, column
$|x(i)|$ of an $n$ by $n$ array. Label the upper and left boundaries
by empty shapes. Given the northwest, northeast, southwest shapes
$A,B,C$ of a square, the southeast shape $D$ is determined as follows.
We write $A+q$ for the shape after a jump to $q$.
For reference, each edge is directed in the order in which the shapes grow.
An edge is called nontrivial when its endpoints differ.
\begin{center}
\begin{tikzpicture}[every node/.style={font=\small},>=stealth]
\node (a) at (0,1.45) {$A$};
\node (b) at (2.1,1.45) {$B$};
\node (c) at (0,0) {$C$};
\node (d) at (2.1,0) {$D$};
\draw[->,ink] (a)--(b);
\draw[->,ink] (a)--(c);
\draw[->,tealpath,thick] (b)--(d);
\draw[->,rustpath,thick] (c)--(d);
\node[anchor=west,text=tealpath] at (2.8,1.06) {East edge $B\to D$ changes when the row mark has occurred.};
\node[anchor=west,text=rustpath] at (2.8,.39) {South edge $C\to D$ changes when the column mark has occurred.};
\end{tikzpicture}
\end{center}
\begin{enumerate}
\item At a mark $A=B=C$. Extend the top row of $A$ by two for a
positive mark or the first column by two for a negative mark.
\item At a blank, if $B=A$ put $D=C$, and if $C=A$ put $D=B$.
\item Otherwise $B=A+x$, $C=A+y$. For $x\ne y$ perform both jumps.
They use disjoint bead sites, since both are addable. For $x=y$,
add to $B=C$ a horizontal domino at the end of the next row if the
common domino is horizontal, or a vertical one at the bottom of
the next column if it is vertical.
\end{enumerate}
The last additions are legal because the two new squares in the
preceding row or column leave room. Each mark initiates a nontrivial
edge along its row and column and each blank carries these indicators
through unchanged. Hence the bottom and right boundaries are
standard tableaux $P,Q$ of common shape. This is the rank-zero
domino growth definition of $G$. Indeed, inserting a signed letter
adds its domino to the subtableau of smaller absolute values at
the top or left as above. Larger dominoes are restored in order.
Two different addable dominoes are either disjoint or overlap in
one square. In the latter case their contents differ by one in
their larger entries and the two jumps complete the $2$ by $2$
square. The equal case is precisely the next-row or next-column
bump. This describes the same row of growth squares.

For later use we give the inverse. In reverse order the outgoing
edges determine the incoming indicators unless both are nontrivial.
If at most one is nontrivial the square is blank and the one jump,
if present, is copied back. If both are nontrivial and $B\ne C$,
undo both different removable jumps of $D$ to obtain $A$. Their
bead sites are disjoint, since two removable letters cannot differ by two. If both outgoing
edges are nontrivial and $B=C$, inspect the added domino $D/B$. A horizontal
domino in row one or vertical domino in column one recovers a
positive or negative mark and $A=B$. Otherwise remove a domino
in the preceding row or column of $B$ in the same orientation.
It is removable because the corresponding row length or column
height exceeds the next by at least two. This uniquely inverts the
rule. Starting with two chains of length $n$ the two empty ends
force the top and left boundaries to be empty by inclusion. Tracing
the edge indicators backwards gives exactly one mark in each row
and column. Thus $G$ is a bijection, and reflection of the array
also gives $G(x^{-1})=(Q,P)$.

For the domino correspondence and its growth rules see
\cite{Garfinkle1990,BonnafeGeckIancuLam2010} and
\cite[Theorem~2 and Proposition~4]{Lam}. If $v(T)$ counts the vertical dominoes
of $T$, the color-to-spin identity in our normalization is
\begin{equation}\label{eq:spin}
                   v(P)+v(Q)=2\negnum(x).
\end{equation}
This is \cite[Theorem~30]{SW}, \cite[Lemma~8]{Lam},
with spin equal to half the number of vertical dominoes.
\begin{example}[One collision and one crossing]\label{ex:growth}
For $x=(2,1)$ and $x'=(-2,1)$ the first row ends with a horizontal and a vertical domino,
respectively. The complete arrays of shapes, including the boundaries, are
\[
\begin{array}{c|ccc}
 x&0&1&2\\ \hline
 0&\varnothing&\varnothing&\varnothing\\
 1&\varnothing&\varnothing&(2)\\
 2&\varnothing&(2)&(2,2)
\end{array}
\qquad
\begin{array}{c|ccc}
 x'&0&1&2\\ \hline
 0&\varnothing&\varnothing&\varnothing\\
 1&\varnothing&\varnothing&(1,1)\\
 2&\varnothing&(2)&(2,2)
\end{array}
\]
The last square bumps a horizontal domino in the first array and completes two distinct jumps
in the second. In quotient words, $P(x)=P(x')=(1,0)$, whereas $Q(x)=(1,0)$ and $Q(x')=(0,1)$.
\end{example}
\subsection{The equal-parameter cycle theorem}\label{sec:wall}
Here we specify the cycle convention for the type $B$ wall, following
\cite{Garfinkle1990,Garfinkle1993,PietrahoCells2008,PietrahoKnuth2009}.
For this convention the fixed square of a domino has \emph{odd} content.
Let the domino $D_m$ of label $m$ have fixed square $(i,j)$.
For comparisons let $T(i,j)=0$ if an index is nonpositive, and let
$T(i,j)=+\infty$ for a missing square with both indices positive.
The alternate domino $D'_m$ keeps the fixed square. Its other square is given by the table, with directions relative to $(i,j)$.
\[
\begin{array}{lccc}
\toprule
\text{Old direction}&\text{Compared entry }h& m<h & m>h\\
\midrule
\text{south or west}&T(i-1,j+1)&\text{north}&\text{east}\\
\text{north or east}&T(i+1,j-1)&\text{west}&\text{south}\\
\bottomrule
\end{array}
\]
Connect distinct labels $m,l$ if $D'_m$ meets $D_l$ or $D'_l$ meets $D_m$. The connected
components are the cycles. Moving through a cycle replaces all its dominoes by their
alternates. A cycle is open if this changes the set of occupied squares and closed otherwise.
Here the core is the initial shape of the domino chain. Moving through the cycle containing
$(1,1)$ vacates this square and changes the core. We use only the other open cycles, called
non-core open cycles \cite[Definition~3.1]{PietrahoCells2008}. These non-core open cycles can
be moved through together, independently of order, preserving rank zero
\cite[Section~4.1]{BonnafeGeckIancuLam2010}. Each loses one original
square and adds one outside the diagram. Different cycles lose distinct
squares, and successive moves are combined by symmetric difference
of the sets of cycles \cite[Proposition~1.5.33]{Garfinkle1990},
\cite[Propositions~3.1.7--3.1.9]{Garfinkle1993}.

In the rank-zero convention a tableau of shape $\lambda$ is special if for every $i\ge1$ the
two lengths $\lambda_{2i-1},\lambda_{2i}$ are equal or both even. Let $\Sp_0(T)$ be the unique
special tableau in the class of $T$ obtained by moving through non-core open cycles. We use
here Garfinkle's specialization and its shape criterion
\cite[Definition~1.5.34 and Theorem~1.5.35]{Garfinkle1990},
\cite[Proposition~3.1.9 and the proof of Proposition~3.1.10]{Garfinkle1993}.
We use Garfinkle's type $C$ grid for this empty-core realization of the
common Weyl group of types $B$ and $C$. In this grid the filled
corners are exactly the removable squares with both indices odd.
Garfinkle's specialization moves through precisely the cycles
containing these corners
\cite[Definitions~1.5.2, 1.5.5--1.5.6 and 1.5.34,
Proposition~1.5.24]{Garfinkle1990}.

\begin{theorem}[Garfinkle and Pietraho]\label{thm:wall-input}
For signed words $x,y$ the following are equivalent.
\begin{enumerate}
\item $x\mathrel{\Wrel}y$.
\item The tableaux $P(x),P(y)$ differ by moving through non-core open cycles.
\item $\Sp_0(P(x))=\Sp_0(P(y))$.
\item $x^{-1},y^{-1}$ belong to the same equal-parameter left cell in type $B_n$.
\end{enumerate}
\end{theorem}
\noindent
For the first equivalence apply \cite[Definition~3.7 and Theorems~3.8--3.10]{PietrahoKnuth2009}
at rank zero, using the clauses concerning the first tableau $T_1(x)=P(x)$.
The adjacent operators are $K$ and the two extra operators
$T^1_{\mathrm{IN}},T^1_{\mathrm{SC}}$ are $\Sw,F$. The second equivalence is specialization.
For the cell statement see \cite{GII,Garfinkle1993} and the formulation in \cite[Section~4.2,
Remark~4.2 and Theorem~4.4]{BonnafeGeckIancuLam2010}. The latter uses parameter index $1$ and
domino rank $1-1=0$. Its left-cell tableau is $Q^0(x^{-1})=P(x)$. We use only the established
equal-parameter statement. The paths in Section~\ref{sec:local} will instead keep the square
of \emph{even} content fixed and will be defined independently.

\subsection{The even-content convention}\label{sec:even-grid}
We will also use Garfinkle's type $D$ grid
\cite[Definitions~1.5.2, 1.5.4, 1.5.8 and 1.5.18]{Garfinkle1990}. Now the fixed square has
\emph{even} content, and the other square is called variable. Use the same
direction table as in Section~\ref{sec:wall} with this new choice of fixed
square. The definition by intersections of original and alternate dominoes
again gives cycles. An open cycle loses one boundary square and gains another.
For a pair of tableaux of the same shape, join open cycles in opposite tableaux
whenever they lose the same square or gain the same square. In a connected
component the unions of the cycles on the two sides form a pair of
\emph{corresponding extended open cycles}
\cite[Definition~2.3.1]{GII}. McGovern's intersection formula
\cite[Lemma~3.1]{McGovern} uses these paired cycles to change
the shapes on the two sides together. For an equal-parameter
comparison, coplactic classes use only bidirectional edges
\cite[\S3.1]{Hohlweg}. The two molecules of the $D_4$ example
in \cite[Figure~8 and Proposition~4.2]{Johnson} illustrate the
difference between this relation and the full cell relation.

On a pair of runner diagrams, the shifted content of a box in row
$r$, column $c$ of runner $e$ is $2(c-r)+e$. Assaf's reading
order sorts the labels by increasing shifted content, breaking
ties by increasing row number \cite[\S5.1]{Assaf}. For three
consecutive labels, the involution in \cite[\S5.2, (5.8)]{Assaf}
fixes a monotone order. In the other cases it uses ordinary dual
equivalence when the extreme contents differ by more than two
and a cyclic permutation for the close triples.

For later use we record three consequences in the convention where
$P$ has the absolute-value labels and $Q$ the time labels.
\begin{itemize}
\item The ordinary Knuth move preserves $P$ and induces the local
tableau operation on $Q$ \cite[Theorem~2.1.19]{GII},
\cite[Lemma~2.11 and Corollary~2.12]{Taskin2012}. In the even-content
grid, boundary endpoints identify the corresponding open cycles
before and after the move, and moving through them commutes with
the operation \cite[Propositions~3.1.2(2) and 3.1.5(1)]{Garfinkle1993},
\cite[end of \S4]{PMG}.
\item Changing the sign in the first time position moves through the
extended cycle through label $1$ on the time side
\cite[Lemma~4.3.7]{PMG}. A closed cycle on that side acts on $Q$
alone. In the open case one must also change the corresponding
cycles in $P$. The fork operation conjugates the first ordinary
triple operation by this sign change \cite[Theorem~4.3.8]{PMG}.
\item The change in the total vertical count for an extended
open cycle is two in absolute value
\cite[Definition~4.2.3 and Proposition~4.2.4]{PMG}. We determine its
sign in Section~\ref{sec:statistics}.
\end{itemize}

\subsection{Evacuation, folding and change of rank}\label{sec:pre-fold}
On an ordinary standard tableau, delete its least entry and slide the
smaller of the available eastern and southern neighbours into the hole
until a corner is reached. Remove this corner. Repeating the operation
and filling the successive removed corners with the labels in decreasing
order gives the evacuation of the tableau. Let $\SE(\lambda)$ consist
of the standard tableaux of shape $\lambda$ fixed by evacuation.
For a permutation $\pi$ of $1,\ldots,m$, reverse complementation sends
$\pi_i$ to $m+1-\pi_i$ in position $m+1-i$. It acts on both ordinary
tableaux by evacuation, while inversion interchanges the tableaux
\cite[Theorems~3.2.1 and 4.1.1]{vanLeeuwen1996}.

For $w\in W_n$ define the two embeddings by the following words,
with each alphabet identified in increasing order with its set of ranks.
\[
 \iota_0(w)=(-w_n,\ldots,-w_1,w_1,\ldots,w_n),\qquad
 \iota_1(w)=(-w_n,\ldots,-w_1,0,w_1,\ldots,w_n).
\]
Write $(U_r(w),V_r(w))$ for their ordinary insertion and recording
tableaux. The images of $\iota_r$ are exactly the permutations of
$2n+r$ fixed by reverse complementation. Indeed, the first half is
forced by the last half, which uses exactly one letter of each opposite
pair, and any middle letter is forced. Both embeddings commute with
inversion since $w$ acts on the entire signed alphabet and fixes zero
when present. Ordinary insertion therefore identifies $W_n$ with
the disjoint union of $\SE(\lambda)\times\SE(\lambda)$ over partitions
of $2n+r$.

Let $G_r=(P^r,Q^r)$ denote the domino growth rule of
Section~\ref{sec:growth} with both initial boundaries equal to $\delta_r$,
so $G_0=G$. The rule at a mark still extends the top row or first column,
and the blank rules are unchanged. We use the following form of
\cite[Proposition~2.3.3 and Theorem~4.2.3]{vanLeeuwen1996}.
For each $\lambda$ of size $2n+r$ there is a bijection
$\Phi_r:\SE(\lambda)\longrightarrow\SDT_r(\lambda)$ such that
\begin{equation}\label{eq:foldbridge}
 G_r(w)=\bigl(\Phi_r(U_r(w)),\Phi_r(V_r(w))\bigr).
\end{equation}
To obtain the chain for $\Phi_r$, remove the largest entry and
then delete the least entry by the slides above. The two lost squares
form the last domino. Repeat on the remaining tableau until the core
is reached. In particular $G_r$ is bijective onto pairs of common shape
and inversion interchanges the two coordinates.

For a change of rank use the map on \emph{pairs}
\[
 \MMT=G_1G_0^{-1},\qquad
 \MMT^{-1}(T,T)=(\tau(T),\tau(T)).
\]
The second formula defines a bijection $\tau$ from rank-one tableaux
to rank-zero tableaux of the same number of dominoes, since the first
map commutes with interchange. The inverse and forward growth rules
suffice to evaluate these maps. For descriptions of $\MMT$ and $\tau^{-1}$ by moving through
cycles see \cite[Theorem~3.1 and Corollary~3.11]{PietrahoRelation2010}.
We use the following consequence of the change-of-rank theorem
\cite[Theorem~3.6]{PietrahoCells2008}, \cite[Definition~2.7 and Theorem~2.8]{PietrahoKnuth2009}.
On $W_n$ the equivalence generated by equality of $Q^0$ or equality
of $Q^1$ is equality of $\Sp_0(Q^0)$. Indeed, the theorem identifies
this join with moving through non-core open cycles of rank zero, and
Section~\ref{sec:wall} identifies that class by its special tableau.
Here the fixed squares at rank zero have odd content.

For the comparison with unequal-parameter cells we use one further
known result. At $b/a=(2r+1)/2$ with $r=0,1$, two elements of $W_n$
lie in the same left cell exactly when their $Q^r$ tableaux agree
\cite[Theorem~3.14]{BonnafeGeckIancuLam2010}. The theorem applies
after the common rescaling to $a=2$, $b=2r+1$. Such a rescaling
preserves the order on the exponents and hence the support of every
basis coefficient in Section~\ref{sec:pre}.
\subsection{Matchings, circle degrees and graph components}\label{sec:circle-input}
A perfect matching pairs all points of a finite ordered set.
Draw its pairs as arcs on one side of a line. It is noncrossing
if two pairs never have alternating endpoints. An arc is outer if
no other arc encloses it. Drawing two such matchings on opposite sides
gives a union of alternating circles, including a two-edge circle
for a repeated pair. These are the diagrams used in
\cite[\S2]{BSI} and \cite[\S6]{BS}.

Give the endpoints of each arc opposite colors. In the notation
of \cite[Lemma~2.1]{BSI} colors zero and one represent $\vee$ and
$\wedge$. An arc is clockwise when its left endpoint has color
one. On a circle with $\ell$ arcs on each side and leftmost color
$e$, the number of clockwise arcs is
\begin{equation}\label{eq:circle-degree}
                       h=\ell-(1-2e).
\end{equation}
Here one counts all $2\ell$ arcs. The two possible degrees are
$\ell-1$ and $\ell+1$.

For a finite graph with vertex set $V$ choose either orientation of
each edge $uw$. Its incidence matrix has column $e_u-e_w$, where
$e_u$ is the coordinate vector at $u$ in $\mathbb Q^V$. The rank
is $|V|$ minus the number of connected components
\cite[Theorem~8.3.1]{GodsilRoyle}. The column span consists of
vectors whose coordinates sum to zero on each component.

\section{From the Hecke graph to word relations}\label{sec:edges}
\subsection{The edge criterion}
We apply the generator formula of Section~\ref{sec:pre} to a cover
in Bruhat order. For equal weights compare the coplactic adjacency
criterion of \cite[\S3.1]{Hohlweg}.
\begin{lemma}\label{lem:edge}
A bidirectional edge with shorter endpoint $w$ has longer endpoint
$z=ws$, $\ell(z)=\ell(w)+1$. It exists exactly when there is a
simple reflection $r$ with
\[
 wr<w,\qquad zr>z,\qquad L(r)\ge L(s).
\]
Here comparisons with a simple neighbor refer to length.
\end{lemma}
\begin{proof}
By the right multiplication formula of
\cite[\S\S5.3--5.4]{BonnafeIancu2003}, the only off-diagonal term of
increasing length in $C_w C_s$ is $C_{ws}$, and all other
off-diagonal terms have smaller length. Thus a two-way edge has
$z=ws>w$, and a return through $r$ requires $wr<w$ and $zr>z$.
The interval $w<z$ is a cover, so the sum in (M1) is empty.
Using $P^*_{w,z}=v^{-L(s)}$, put $d=L(r)-L(s)$. The return
coefficient is bar invariant and congruent to $v^d$ modulo the
negative part. Consequently
\[
 [C_w]C_z C_r=
 \begin{cases}
 0&d<0,\\
 1&d=0,\\
 v^d+v^{-d}&d>0 .
 \end{cases}
\]
The last two cases give precisely the stated inequality.
\end{proof}

\begin{proposition}\label{prop:graph}
The relations on inverse words in the middle column of Theorem~\ref{thm:main} are precisely the left-molecule relations.
In type $B$ the set of bidirectional edges is constant in each open chamber
and on the wall. The wall edge set is the union of the two chamber edge sets.
In particular the wall relation $\Wrel$ is the join of the two strict-chamber relations
$\Brel$ and $\Erel$, that is, the smallest equivalence containing both.
\end{proposition}
\begin{proof}
Distinct commuting generators do not witness the loss of a descent, since each fixes the
simple root of the other. For $s_i,s_{i+1}$ of equal weight the only possibilities in
Lemma~\ref{lem:edge} are the two ordinary Knuth interchanges. Indeed, swapping an increasing
pair loses the descent on its left or right exactly when that neighboring letter lies strictly
between the swapped values.

In type $B$, a step by $t$ from its shorter endpoint has $x_1>0$.
It loses the $s_1$ descent exactly when $x_1>x_2>-x_1$, and the weight test is $a\ge b$. This
gives $F$. A step by $s_1$ from its shorter endpoint has $x_1<x_2$. It loses the $t$ descent
exactly when $x_1<0<x_2$, and its weight test is $b\ge a$. This gives $\Sw$. Together these
tests prove the three assertions in type $B$, including the join.

In type $D$, $u$ and $s_1$ commute. For the tableau version of the fork
operation compare \cite[Theorem~4.3.8]{PMG}. The only additional adjacent pair is $u,s_2$. The map
$x\mapsto xt$ takes the descent tests for $u,s_2$ on $x$ to those for $s_1,s_2$ on $xt$, since
$x_1+x_2<0$ is equivalent to $-x_1>x_2$. It intertwines the respective swaps because $ut=ts_1$
and $s_2t=ts_2$. This uses no comparison between lengths in different groups. Thus the extra
operation is $JK_1J$ on signed words. The other $K_i$ for $i>1$ commute with $J$.
Every $\Drel$-path with even endpoints uses an even number of $J$'s. Pair successive
occurrences, and within each such pair conjugate each intervening move by $J$, inserting $JJ$
between moves. This is a path on even words using only the type $D$ edges. Conversely each
such edge expands into $K,J$ moves.
\end{proof}
\begin{example}[Two return coefficients in rank two]\label{ex:two-returns}
The two increasing steps in the following diagram are right
multiplications by $t$ and $s_1$. The labels below the arrows
are the conditions for a return.
\[
\begin{tikzpicture}[baseline=(v.center),each/.style={inner sep=3pt}]
\node[each] (u) at (0,0) {$(2,1)$};
\node[each] (v) at (3.6,0) {$(-2,1)$};
\node[each] (w) at (7.2,0) {$(1,-2)$};
\draw[->,thick,tealpath] (u) -- node[above] {$t$} node[below] {$a\geq b$} (v);
\draw[->,thick,rustpath] (v) -- node[above] {$s_1$} node[below] {$b\geq a$} (w);
\end{tikzpicture}
\]
At the first step the lost descent is $s_1$, so the difference
of weights in Lemma~\ref{lem:edge} is $a-b$. At the second it
is $t$, giving $b-a$. The three inverse words form one wall
molecule. On either side precisely one of the two edges survives.
\end{example}

\subsection{The wall and the larger sign weight}
By Theorem~\ref{thm:wall-input} and Proposition~\ref{prop:graph}, equal-parameter molecules in
type $B$ coincide with left cells and have label $\Sp_0(P(x))$. The next example shows why specialization is needed.

\begin{example}[Moving through a non-core cycle]\label{ex:wall}
The exchange $\Sw$ takes $(1,-2)$ to $(-2,1)$. Their insertion tableaux are displayed below. The marked squares have odd content.
\begin{center}
\begin{tikzpicture}[x=.56cm,y=-.56cm,every node/.style={font=\small}]
\foreach \a in {0,7}{
\begin{scope}[shift={(\a,0)}]
\fill[tealpath!16] (1,0) rectangle (2,1);
\fill[rustpath!17] (0,1) rectangle (1,2);
\draw[ink,thick] (0,0) rectangle (2,1);
\node at (.5,.5) {$1$}; \node at (1.5,.5) {$1$};
\node at (.5,1.5) {$2$};
\end{scope}}
\draw[ink,thick] (0,1) rectangle (1,3);
\node at (.5,2.5) {$2$};
\draw[ink,thick] (7,1) rectangle (9,2);
\node at (8.5,1.5) {$2$};
\draw[->,thick,tealpath] (2.5,1.2) -- (6.5,1.2) node[midway,above] {cycle $\{2\}$};
\end{tikzpicture}
\end{center}
The fixed square of domino $2$ is $(2,1)$. Its northeast neighbor carries $1$, so the southern
partner moves east. The resulting shape $(2,2)$ is special. The wall identifies these two
words. For $b<a$ the only possible move in rank two is $F$, which
leaves the second letter unchanged. Hence the words are separated.
\end{example}

We derive the zero-prefix rule from ordinary insertion.
It is useful to keep track of the alphabet, since changing a sign changes the
entries of the ordinary tableau.

\begin{lemma}[A prescribed last letter]\label{lem:last}
Among words of distinct letters with a fixed final letter $h$, equality of ordinary insertion
tableaux is generated by Knuth moves which leave $h$ in its final position.
\end{lemma}
\begin{proof}
Fix the insertion tableau $T$ of size $m$. Call a corner eligible if reverse row deletion
there ejects $h$. For each eligible corner, the prefix tableau after deleting it is uniquely
determined. Thus all words using that corner are connected by moves on their first $m-1$
positions, by Knuth's theorem.

For two distinct eligible corners $X,Y$, choose the corner $Z$ of the smaller shape given by
Lemma~\ref{lem:corner}. Take a standard recording tableau on the shape with $X,Y,Z$ removed,
for instance by filling successive rows in order. Append the last three labels in the orders
$Z,X,Y$ and $Z,Y,X$ to make two recording tableaux. Both are standard. The inverse
correspondence with insertion tableau $T$ gives words ending in $h$, since the final corners
are eligible. The content of $Z$ lies between those of $X,Y$, so by the dual equivalence rule
in Section~\ref{sec:ordinary} the words differ by one Knuth move on their last three letters.
They have the same last letter, forcing the move to exchange the preceding two letters. It
connects the two corner classes. If there is only one eligible corner the prefix argument
already suffices.
\end{proof}

\begin{proposition}[A prescribed first letter]\label{prop:plus}
Let $u,v$ be words of distinct letters avoiding $h$. Then
$\RS(hu)=\RS(hv)$ exactly when $u$ and $v$ are connected by $K$
and interchanges of the first two letters when they lie on opposite
sides of $h$. In particular, for signed permutations,
\[
 x\mathrel{\Brel}y\quad\Longleftrightarrow\quad
 \RS(0x)=\RS(0y).
\]
\end{proposition}
\begin{proof}
Each allowed interchange gives a Knuth move on the prefixed word, since
$h$ lies between the two letters in a boundary interchange.
Conversely, the equality implies that $hu$ and $hv$ have the same actual
letters and are Knuth equivalent. Reversal interchanges the two kinds of
Knuth moves. The reversed words consequently have the same insertion
tableau as each other and end in $h$. Apply Lemma~\ref{lem:last}
and reverse the resulting path. Every move either avoids the initial $h$
or exchanges the next two letters, which must then straddle $h$.
Deleting the initial letter gives precisely the allowed path.
Taking $h=0$ proves the last assertion.
\end{proof}

\begin{example}[The role of the prefix]
Both $(0,1,-2)$ and $(0,-2,1)$ give the tableau with first row $(-2,1)$ and second row $(0)$.
Their reversals $( -2,1,0)$ and $(1,-2,0)$ both give the tableau with rows $(-2,0)$ and $(1)$.
Reverse deletion at the upper corner ejects $0$ directly, while deletion at the lower corner
sends $1$ up and displaces $0$. Thus the two eligible corners are joined by the move in
Lemma~\ref{lem:last}.

The common positive and negative subwords of $x=(2,1,-3)$ and $y=(2,-3,1)$ do not suffice to
identify their molecules for $b>a$. The word $x$ is strictly decreasing and its first two
signs agree, so it admits no move at all. This illustrates the distinction from allowing
arbitrary adjacent exchanges of opposite signs as in \cite[proof of
Proposition~3.8]{BonnafeIancu2003}.
\end{example}

\section{Local operations on domino tableaux}\label{sec:local}
The relations $\Erel$ and $\Drel$ share the ordinary Knuth moves. We first determine their
action on the recording tableau, then compute the effect of the additional sign change.
\subsection{Ordinary Knuth moves}
The \emph{spread} of three integers is the largest minus the smallest.
We identify a recording tableau with its quotient word and fix
monotone triples when regarding $K_i$ as an involution.
The ordinary tableau action is recalled in Section~\ref{sec:even-grid}.
The two-runner formula below relates it to the content involution
of \cite[\S5.2, (5.8)]{Assaf}. The spread-two case requires
identifying which of two possible rotations occurs.
\begin{lemma}[Knuth moves in shifted contents]\label{lem:quotient-growth}
For a signed permutation, let $Q$ be the word of larger contents of
the dominoes in its rank-zero recording tableau. An ordinary
Knuth move on three consecutive letters preserves the insertion
tableau and acts on the corresponding triple of $Q$ by the following
involution $K$, leaving the other letters unchanged. A monotone triple
is fixed. For a nonmonotone triple of spread greater than two, interchange
the extremes. For spread two use, for any $d$,
\[
 (d,d+2,d+1)\longleftrightarrow(d+1,d,d+2)
\]
and its reflection under $q\mapsto 1-q$. Moreover, two consecutive
letters of $Q$ have the same order as the corresponding input letters.
\end{lemma}

\begin{proof}
For this proof abbreviate $\mathcal B(\lambda)$ to $S$.
A domino of content $x$ is addable exactly when $x-2\in S$ and
$x\notin S$. It moves the bead $x-2$ to $x$. It is horizontal when
$x-1\notin S$ and vertical otherwise. These assertions follow by
examining the affected row or two equal rows. The contents in any
three successive additions are distinct. Indeed, to repeat $x$ one
must both refill $x-2$ and empty $x$, requiring two intervening moves.

Restriction to a prefix discards later rows of the growth array. We may standardize the
remaining absolute values, preserving signs, because removing an empty column merely removes a
repeated boundary. In the proof of the triple rule we may therefore truncate just after the
triple and later append the common suffix.

Delete the input letter of largest absolute value $m$ and regard its
reinsertion as carrying a marked outer domino through subsequent
growth steps of the smaller word. At its input position the marked
domino is placed at the end of the top row for $+m$ or the bottom
of the first column for $-m$. Its content $x$ is respectively the
largest or smallest addable one. At a later step let $u$ be the
smaller word's next content, with both $u,x$ addable at $S$. The
output content of the recording tableau and the new mark, read across the last column of the growth array, are
\[
 (u,x)\quad(u\ne x),\qquad
 (y,y)\quad(u=x),\qquad
 y=\begin{cases}
 2+\max\{p\in S:p<x-2\},&x-1\notin S,\\
 \min\{p\notin S:p>x\},&x-1\in S.
 \end{cases}                                                    \tag{G}
\]
In either case update $S$ by the smaller word's step $u$.
Indeed the marked domino is the last to be reinserted in the
recursive domino insertion rule. Disjoint dominoes commute.
When their intersection has one square, completing the local
$2\times2$ square preserves the content of each crossing step.
For complete overlap, the end of the next row or the next column
gives exactly the two formulas in (G). This also proves directly
that deleting the largest letter deletes the marked domino from
the insertion tableau. Transposing diagrams replaces each content
by $1-q$ and interchanges the two directions in (G). Negating all input
letters transposes every shape by the growth rules. It reverses the
integer order, exchanging the reflected Knuth cases.

We first check the order assertion by induction on the word length.
A positive new maximum outputs a content greater than its predecessor
and greater than the next output, if these exist. For the predecessor
this follows because the preceding step left an occupied site, and
for the successor the only possible collision bumps to a smaller
content. Reflection treats a negative new maximum. For two steps
$u,v$ crossed by an existing mark, the only cases to check are
collisions. If the mark equals $u$, its new position $y$ cannot pass
$v$. In fact $y$ is the nearest addable site on the indicated side of
$u$ after that step. For a horizontal bump the sites from $y-1$
through $u-1$ are then empty, by (G), with $y-2$ occupied.
The vertical case is the reflection. If $y=v$, the next collision continues
in the same direction, as is seen at site $y-1$ after moving $u$.
If the mark equals $v$ and $u<v$, its collision still outputs a
value greater than $u$. For $u=v-1$ it bumps right, $u=v-2$ is
impossible for simultaneously addable sites, and for $u\le v-3$
a left bump is at least $u+2$ because $u$ is occupied.
Reflection covers $u>v$.

We now verify the Knuth assertion by the same induction. If the
deleted letter is later than the triple, the result follows by
appending a common suffix. If it is earlier, we must check that
passing its mark through a pair of $K$-related triples gives another
such pair and the same departing mark. A mark absent from the
triple passes unchanged. Write $a<b<c$ for its sorted contents.
For $c-a>2$ there are two pairs to check.

\smallskip
\noindent\emph{The pair $(b,a,c),(b,c,a)$.}
Cross the common first step, with output $d$. If the resulting
mark misses $a,c$, the last two letters simply exchange, and $d$
lies between them by order preservation. Otherwise by reflection
the resulting mark is $a$. First compute its collision value $y$ in the order $(b,a,c)$. We claim $y<b$ and $y\le c-3$.
A left bump gives $y<a$. For a right bump, $a-1$ must be occupied
just after the step $b$. If $b=a+1$, this step has just emptied $a-1$.
If $b=a+2$, the site $a$ was occupied before $b$ and could not have been
the incoming mark. Thus the mark must have collided at $b$ and bumped
left to $a$. For the bead set $S$ just before $b$, rule (G) gives
\[
                 a=2+\max\{p\in S:p<a\}.
\]
In particular $a-1$ was vacant and remains vacant. A right bump therefore
requires $b\ge a+3$, in which case $b-2$ is newly vacant and
$y\le b-2\le c-3$. Moving $c$ before $a$ changes only $c-2,c$ and
cannot affect this collision. The outputs are
$(d,y,c)$ and $(d,c,y)$, with $y<d<c$
by order preservation and common mark $y$.

\smallskip
\noindent\emph{The pair $(a,c,b),(c,a,b)$.}
An initially addable mark $b$ acts only at the common last step,
whose output lies
between $a,c$ by order preservation. By reflection the remaining
case is a mark $a$. A left bump, or a right bump to $y\le c-3$,
is unaffected by first moving $c$. Thus the outputs start $y,c$
and $c,y$, with the same mark and the same smaller shape before
the common last step. Again its output lies between them.
Otherwise the right bump passes the occupied sites through $c-3$,
and $c-2$ is occupied as well. Since $c$ is vacant, the first empty
site to the right of $a$ is $c-1$ or $c$. In the order beginning with $c$,
the bump at $a$ now goes to $c-2$. The only available middle
values $b$ after moving $a,c$ are $c-2$ and, if empty, $c-1$, since all sites strictly between $a$ and $c-2$ are still occupied.
Formula (G) gives the full list, with $z$ the first empty site
strictly above $c$ in the original abacus.
\[
\begin{array}{cc|cc|c}
 y&b&\text{first output}&\text{second output}&\text{departing mark}\\ \hline
 c-1&c-2&(c-1,c,c-2)&(c,c-2,c-1)&c-1\\
 c-1&c-1&(c-1,c,c-2)&(c,c-2,c-1)&c-2\\
 c&c-2&(c,z,c-2)&(c,c-2,z)&z
\end{array}
\]
These are precisely the required moves, the first two of spread two.

\smallskip
\noindent\emph{The pair of spread two.}
By reflection take $(a,a+2,a+1),(a+1,a,a+2)$.
The initial sites $a-2,\ldots,a+2$ have occupancy $11000$.
Put $e=2+\max\{p\in S:p<a-2\}\le a-1$.
For a mark $a$ or $a+1$ the outputs from (G) are respectively
\[
 (a+1,a+2,e),\ (a+1,e,a+2)
 \qquad\text{or}\qquad
 (a,a+2,e),\ (a,e,a+2).
\]
The departing mark is $e$ in each case. This finishes the crossing
check.

\smallskip
\noindent\emph{The deleted letter lies in the triple.}
It suffices by reflection to insert $+m$. The smaller word is
identical on the two sides. Write $r,s$ for its consecutive steps
and $x$ for the largest addable content immediately before them.
The largest addable content $y$ after $r$ is $x+2$ if $r=x$,
$x+1$ if $r=x-1$, and $x$ otherwise. This follows from
$x=2+\max S$. If $r>s$, the mark is inserted between these steps
or after both. The outputs are $(r,y,s)$ and $(r,s,y)$ with
common mark $y$. Indeed $r\le y-2$ and $s<r$.

If $r<s$, the mark is inserted before both steps or between them.
For $r\le x-3$ the outputs are $(x,r,d)$ and $(r,x,d)$ with
the same departing mark, since the mark crosses $r$ unchanged.
Order preservation gives $r<d<x$. The case $r=x-2$ is impossible.
For $r=x-1$ one has $s=x$ or $x+1$, and (G) gives
$(x,x-1,x+1)$ and $(x-1,x+1,x)$ with common mark $2x+1-s$.
Finally $r=x$ forces $s=x+2$, since $x-1$ cannot be a source
bead. In this case the outputs are $(x,e,x+2)$ and $(x,x+2,e)$,
where $e$ is the collision value for $x$ before $r$. The second
row is unchanged by adding to the first row, so the two collisions
give the same mark $e<x$.

All the displayed pairs are related by the stated $K$. At the cut just after the triple the smaller insertion tableaux agree by
induction or by identity of the smaller words. The common departing mark therefore gives identical insertion
tableaux after the triple, and subsequent growth agrees as well.
\end{proof}

\begin{example}[Two consecutive left bumps]\label{ex:collision}
Consider the move
\[
       (1,-2,6,4,3,5)\ \xrightarrow{K_4}\ (1,-2,6,4,5,3).
\]
Deleting $6$ gives recording words $(1,-1,3,1,5)$ and $(1,-1,3,5,1)$.
After $(1,-1)$ the bead set is $\{1,-1,-2,-4,-5,\ldots\}$.
On the first side the incoming mark $3$ bumps to $1$ at $b=3$ and
then to $0$ at $a=1$. The full recording words are
\[
           (1,-1,3,1,0,5)\quad\text{and}\quad(1,-1,3,1,5,0).
\]
\end{example}

There are two useful descriptions of the recording operation.
For the domino version via Vogan's map see
\cite[Section~2.3.1, Lemma~2.11 and Corollary~2.12]{Taskin2012}.
On the two runner diagrams, read the labels by increasing shifted content
$2(c-r)+e$, breaking ties in increasing row number. This is the content
reading order of \cite[Section~5.1]{Assaf} with the rows drawn downwards.
The three labels under consideration have distinct shifted contents.
In this order $K_i$ is Assaf's involution $D_{i+1}$ for two components
\cite[Section~5.2, equation~(5.8)]{Assaf}. Indeed, for spread greater
than two the nonmonotone case interchanges the two extreme positions.
For spread two the standardized label orders are paired as
$132\leftrightarrow213$ and $312\leftrightarrow231$, precisely the two
rotations in Lemma~\ref{lem:quotient-growth}. Monotone orders are fixed.
The lemma proves directly that these are the actions induced by the signed inputs.

\subsection{The paths of a quotient word}\label{sec:paths}
Call a block containing one bead a \emph{singleton}. Its occupied runner is its color, and the
point at that block in a horizontal cut of the diagram is a \emph{port}. Time runs downwards.
The following four local pictures show the ports at the affected blocks, with the initial
counts above and the resulting counts below. All other ports continue vertically.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \z/\a/\b/\c/\d/\nam in {0/2/0/1/1/cup,3.15/1/0/0/1/right shift,6.3/2/1/1/2/left shift,9.45/1/1/0/2/cap}{
\begin{scope}[shift={(\z,0)}]
\draw[ink!20,dashed] (0,0)--(0,1) (1.2,0)--(1.2,1);
\node at (0,1.34) {$\a$}; \node at (1.2,1.34) {$\b$};
\node at (0,-.34) {$\c$}; \node at (1.2,-.34) {$\d$};
\node[ink] at (.6,-.83) {\nam};
\end{scope}}
\begin{scope}[tealpath,line width=1.2pt]
\draw (0,0) .. controls (0,1) and (1.2,1) .. (1.2,0);
\draw (3.15,1) -- (4.35,0);
\draw (7.5,1) -- (6.3,0);
\draw (9.45,1) .. controls (9.45,0) and (10.65,0) .. (10.65,1);
\foreach \a/\b in {0/0,1.2/0,3.15/1,4.35/0,7.5/1,6.3/0,9.45/1,10.65/1}
\fill (\a,\b) circle (2pt);
\end{scope}
\end{tikzpicture}
\end{center}
A path ending in two ports of the last cut is called open, and its two endpoints form an arc
of the terminal matching $M_T$ of the tableau $T$.
A component without ends is a closed loop. Two arcs cross if their
endpoints alternate in increasing order.
\begin{lemma}[Cycles on the abacus]\label{lem:abacus-cycles}
At each stage maintain a path end at every block with a single bead,
colored by its occupied runner.  Join ends in the order prescribed by
the following operations at gap $j$.  The two entries in each state
are $B_{j-1},B_j$.
\[
\begin{array}{ccl}
 (2,0)&\longrightarrow(1,1)&\text{create a cup between the two blocks},\\
 (1,0)&\longrightarrow(0,1)&\text{move the left end to the right block},\\
 (2,1)&\longrightarrow(1,2)&\text{move the right end to the left block},\\
 (1,1)&\longrightarrow(0,2)&\text{join the two ends by a cap}.
\end{array}
\]
Each operation contributes one edge carrying its step label.  These operations give a noncrossing
matching on the terminal singletons and possibly closed loops. The
two ends of each open path have opposite colors. Reversing any
selection of components by switching the colors of their letters
gives a legal word with the same sequence of block counts.
\end{lemma}
\begin{proof}
Draw a horizontal level for each step and draw each step between
its two adjacent blocks, continuing all other singletons straight
through it. At a cup the new colors are $1-e,e$. A shift preserves
the end's color. At a cap the incoming colors are $e,1-e$.
Hence the pairing remains noncrossing with opposite colors at
paired ends. Switching colors on whole components preserves
all these local requirements, while the empty and full blocks
have no choices of color. Equivalently each new step moves its
indicated bead to a vacant site. This proves the assertion.
\end{proof}

This description defines the paths used below without relying
on a cycle calculus. In square coordinates the fixed square of a
jump at gap $j$ is the one of even content $2j$. Its other square
has content $2j-1$ or $2j+1$ according to the runner. The fixed
squares on a diagonal enter in northwest to southeast order.
In particular a switch of colors retains each fixed square.
There is a related encoding of pairs of standard tableaux by oriented
diagrams in \cite[Remark~6.5 and the discussion after (6.22)]{BS}.
To compare conventions, take the two charges to be
equal to $N>n$ (offset zero, with the index interval large enough to
include all steps) and take runner zero first. Omit the permanently
full blocks below $-N$. By \cite[Remarks~2.1 and 6.5]{BS}, our block $j$
then has position $N+1+j$ and the step at gap $j$ has
residue $N+j$. A vacant or full block corresponds to $\circ$ or $\times$,
and a singleton of color zero or one to $\vee$ or $\wedge$, respectively.
With time running down the page, creation of two ports is a cup here
and a cap there. We use only the four operations in the displayed table.

\begin{example}[A loop with two shifts]\label{ex:loop}
For the quotient word $(1,3,0,2)$ only blocks $-1,0,1$ are involved. In the table a dot
denotes an empty block, $*$ a full block, and a digit the color of a singleton.
\[
\begin{array}{cc|ccc|l}
\toprule
 \text{Step}&q&-1&0&1&\text{Operation}\\
\midrule
0& & * & \cdot & \cdot &\text{initial}\\
1&1&0&1&\cdot&\text{cup}\\
2&3&0&\cdot&1&\text{right shift}\\
3&0&\cdot&0&1&\text{right shift}\\
4&2&\cdot&\cdot&*&\text{cap}\\
\bottomrule
\end{array}
\]
All four letters belong to one loop. Switching runners produces $(0,2,1,3)$ with the same final shape.
\end{example}
\begin{lemma}[Paths and domino cycles]\label{lem:dictionary}
In the convention of Section~\ref{sec:even-grid}, the path components
of Lemma~\ref{lem:abacus-cycles} are the domino cycles.
Complementing the colors of one component moves through its cycle.
For a pair of tableaux of equal shape, superimpose the two terminal
matchings, keeping parallel edges. Each alternating circuit specifies
a pair of corresponding extended open cycles, one in each tableau.
\end{lemma}
\begin{proof}
At a cut of shape $\lambda$ put
\[
 h(d)=\#\{p\in\B(\lambda):p\ge d\}
     =\max\bigl(\{0,-d\}\cup\{r:(r,r+d)\in\lambda\}\bigr).
\]
The equality follows by counting the rows with $\lambda_r-r\ge d$.
For block $j$ put $u=h(2j)$ and $w=h(2j+2)$, so $B_j=u-w$.
At a singleton of color $e$, the odd diagonal $2j+1$ has height
$w+e=u-1+e$. Attach to the port the square
\[
                         (u,u+2j+1).
\]
This square is removable if $e=1$ and addable if $e=0$, since an ordinary
cell addition on diagonal $2j+1$ moves the bead $2j$ to $2j+1$.

For a jump at gap $g$, the fixed square has content $2g$ and the two
possible variable squares have contents $2g-1$ and $2g+1$.
Hence at a step involving block $j$, exactly one of the original and alternate
variable squares is on diagonal $2j+1$. The table gives its direction
from the fixed square, using compass directions. Here $u,w$ denote values
just before the step. An arrival at $j$ has gap $j$ and fixed square
$(u+1,u+1+2j)$. A departure has gap $j+1$ and fixed square
$(w+1,w+3+2j)$. Indeed the new square on the even diagonal increases
its height by one.
\[
\begin{array}{lcccc}
\toprule
\text{Event at }j & B_j\text{ before}&\text{Fixed row}&\text{Direction}&
  \text{Variable row}\\
\midrule
\text{Arrival}&0&u+1&E&u+1\\
\text{Arrival}&1&u+1&N&u\\
\text{Departure}&2&w+1&S&w+2\\
\text{Departure}&1&w+1&W&w+1\\
\bottomrule
\end{array}
\]
For an arrival the northeast test square is in row $u$ on diagonal $2j+2$.
It has an earlier label or a nonpositive index exactly when $u\le w$.
For a departure the southwest test square is in row $w+2$ on diagonal
$2j$ and the corresponding condition is $w+2\le u$. These tests give the alternate
directions. For an original partner the same entries follow from the
orientation test in Section~\ref{sec:abacus}. In each row the variable row equals
$h(2j)$ on the singleton side.

Thus a port represents the same square until it is consumed. Its row increases by
one between successive occurrences of a port at $j$, since exactly one arrival
separates them. The original partner lies on this odd diagonal for an
arrival on runner $1$ or a departure on runner $0$. Thus the attached
square is original at creation exactly for color $1$, and original at
consumption exactly for color $0$. The two incident labels therefore link an
original to an alternate, and every such link is accounted for.

At each cut the heights $h(2j)$ are sums of the counts $B_i$ for $i\ge j$
and depend only on the gap sequence. Reversing a component
keeps the fixed squares and exchanges the two partners at each step
on it. At the final cut an open path loses its color-one square and gains its
color-zero square. The same terminal port in the two tableaux specifies
the same square and the same choice of loss or gain. Alternating between the two matchings therefore
implements the boundary identifications of \cite[Definition 2.3.1]{GII}.
\end{proof}

\subsection{Changing the first sign}\label{sec:frontier}
We translate the extended-cycle rule of \cite[Lemma~4.3.7]{PMG}
to the two runners of the quotient word.

\begin{lemma}[First sign change]\label{lem:frontier}
Let $G(w)=(P,Q)$ for a nonempty signed permutation $w$. Draw the
abacus paths of $Q$ and $P$ and identify the two terminal ports at
each singly occupied block of their common final shape. Let $L$ be
the component of this joined diagram containing the first edge of $Q$.
Then $G(Jw)$ is obtained by complementing the runner of every letter
on $L$, in both words, and leaving all other letters unchanged.
In particular, the gap of every letter stays the same.
\end{lemma}

\begin{proof}
Apply \cite[Lemma~4.3.7]{PMG} with the time alphabet on the side
containing the label $1$, hence with $Q$ on that side in our
convention. By Lemma~\ref{lem:dictionary}, the component through
the first edge is either a closed cycle in $Q$ or the joined
component of the corresponding extended open cycles in $Q$ and
$P$. In either case moving through it complements exactly the
indicated runners. All gaps are unchanged.
Indeed, the even-content fixed square stays in place under a
cycle move. The other square changes side, so the larger content
switches between $2j$ and $2j+1$ at the same gap $j$. This also
explains why a closed cycle through $1$ changes $Q$ alone.
\end{proof}

\begin{example}[An open first edge]
The positive word $(1)$ gives $P=Q=(1)$ in quotient notation. Each tableau has a cup from
block $-1$ to block $0$. Gluing the ends joins both cups into one loop. Negating the input
changes both quotient words to $(0)$, changing the common shape from $(2)$ to $(1,1)$. In
Example~\ref{ex:growth}, by contrast, the first two recording edges already close up within
$Q$, so the first sign change leaves $P$ fixed.
\end{example}
\subsection{The recording graph and transport of open paths}\label{sec:rec}
Write $K$ also for the shifted-content rule of
Lemma~\ref{lem:quotient-growth}, and $F$ for interchanging an initial
$01$ and $10$ in a quotient word. These initial pairs are exactly
the two fillings of the initial $2\times2$ square. The first two
input letters give this shape if and only if their absolute values
decrease. Indeed, for increasing absolute values both additions
are at the top or left extreme and their shape cannot be a square.
For decreasing absolute values the two first additions from the
empty shape meet at a growth square. Either they are different
and complete the square, or the equal jump bumps into the next
row or column and again gives the square. In this case the two
initial jumps in $Q$ make a closed loop, so
Lemma~\ref{lem:frontier} gives exactly the stated $F$ rule.

The \emph{recording graph} has the legal quotient words of length $n$ as
vertices and the nontrivial $K,F$ moves as edges. We write $T\sim T'$
for membership in the same component.
The order assertion of Lemma~\ref{lem:quotient-growth} and the square
test show that every allowed step on $Q$ lifts with any prescribed
$P$ of the same shape. Consequently
\begin{equation}\label{eq:lift}
 x\mathrel{\Erel}y\quad\Longleftrightarrow\quad
 P(x)=P(y)\quad\text{and}\quad Q(x)\sim Q(y).
\end{equation}
In the following arguments a letter has a \emph{gap}
$\lfloor q/2\rfloor$ and a \emph{color} $q\bmod 2$.
A fully paired word is a sequence of consecutive pairs of opposite
colors at the same gap. An empty word is allowed.
\begin{lemma}[Transport of open paths]\label{lem:port-transport}
An elementary $K$ or $F$ move leaves the terminal matching of single
blocks unchanged. Reversing the colors on any specified set of open
paths commutes with that move. The paths on either side are identified
by their terminal endpoints. No assertion of a bijection of closed
loops is needed.
\end{lemma}

\begin{proof}
For the endpoint correspondence and compatibility with moving
through cycles in the ordinary $K$ case, compare
\cite[Propositions~3.1.2(2) and 3.1.5(1)]{Garfinkle1993}.
For the type $D$ extension of the latter, see
\cite[end of \S4, p.~16]{PMG}. We give the port description with
our parity convention and include the initial $F$ move.
Recall the local construction, also for a segment cut out of a word.
A letter $2j+e$ moves a bead of color $e$ from block $j-1$ to block $j$.
At each cut draw a port for each block occupied by exactly one bead.
Continue unaffected ports vertically. At each of the two affected blocks
there is a port on exactly one side of the step. Join these two ports
by an edge carrying the letter of the step. Thus each internal port has
degree two. The local pieces are paths between boundary ports and
possibly some closed loops.

Changing the colors on a component means exchanging the two runner
indices on its ports and on the edges representing steps.
This is legal. At the source, an input port has color $e$ and an
output port has color $1-e$, according to which exists.
At the destination, an input port has color $1-e$ and an output port
has color $e$. All four rules are preserved, and a full or empty block
needs no color choice. In particular, such a change leaves the
uncolored diagram unchanged. It suffices to compare the boundary
pairings in the window of a move and to check compatibility with
changing colors along its boundary paths. A global open path can
traverse several such local paths but cannot contain a local closed
loop.

The initial pair for $F$ forms a closed loop with no boundary ports.
For $K$, first suppose the smallest and largest gaps in the triple
differ by at least two, where the gap of a letter $u$ is
$\lfloor u/2\rfloor$. The extreme letters then differ by at least
three. On a nonmonotone triple the move interchanges two consecutive
steps on disjoint pairs of blocks. The corresponding path pieces
commute, so each step stays on its own transported component.
If the three gaps are different, their order determines all comparisons
independently of the colors. If a gap occurs twice, those two steps
must transfer both beads from a full block to an empty one.
The third step acts on disjoint blocks. The two transfers consequently
make an isolated local loop, so their relative order is unaffected by
any boundary-path reversal. This also shows that monotonicity is
preserved in this case.

It remains to treat two adjacent gaps. Three occurrences of just one
gap are impossible. By translating the blocks and, if necessary,
reflecting them, interchanging beads with holes and exchanging the
runners, take the left gap to occur twice. The reflection with these
interchanges reverses the letter order and preserves the local $K$
rule. Subtracting an even constant, write the left letters as $0,1$
and the right letter as $r\in\{2,3\}$. Name the blocks from left to
right $A,B,C$. Initially $A$ is full, and the initial occupancy $m$
of $B$ is either zero or one, since its net change is $+1$.
For $m=0$ the right step has to follow the left step of its own color.
For $m=1$ the initial bead at $B$ must have the color of the right
step, which precedes the left step of that color. In both cases
$C$ must initially lack that color. These conditions give all orders
in the table. Digits denote successive letters.
\[
\begin{array}{c|c|c|c}
 m&r&\text{monotone order}&\text{orders exchanged by } K\\ \hline
 0&2&012&102\longleftrightarrow021\\
 0&3&013&103\longleftrightarrow130\\
 1&2&210&201\longleftrightarrow120\\
 1&3&310&301\longleftrightarrow031
\end{array}
\]
There are exactly two boundary ports among these three blocks, one at
$B$ and one at $C$, each taken on its unique singly occupied side.
They must be paired. In the monotone column and on the left of every
arrow the two left transfers are consecutive, from a full $A$ to
an empty $B$, and hence form a closed loop. The single right transfer
lies on the boundary path. On the right of every arrow the right
transfer separates the left transfers. The two left transfers are
joined at $A$, and the right transfer is joined to one of them at $B$,
so all three transfers lie on the boundary path.
Changing its colors therefore exchanges the two rows for the same
$m$ in each column and on each side of the arrows. This verifies the
claim for both the ordinary and spread-two rules, including the case
where a local loop appears or disappears. Gluing the window back into
the word proves the lemma.
\end{proof}

\section{Paired words and separated shuffles}\label{sec:shuffle}
We now work entirely with legal quotient words. For a word the terminal runner diagrams record
the final shape. A shuffle of two words is an interleaving that preserves the order within
each word.
\begin{lemma}[Connectivity of fully paired words]\label{lem:fully-paired}
Let $\mu$ be a Young diagram, with cell content $j=c-r$ in row $r$ and
column $c$. Take two copies of $\mu$, called runners $0$ and $1$.
A quotient word $q$ records a sequence of single-cell additions on the
two runners, each runner remaining a Young diagram at every step.
Adding a cell of content $j$ on runner $e$ records $2j+e$.
Write
\[
 B^+(j)=(2j,2j+1),\qquad B^-(j)=(2j+1,2j).
\]
A word is fully paired if it consists of consecutive blocks $B^\pm(j)$.
All fully paired words ending at $(\mu,\mu)$ are connected by $K$ and $F$.
Intermediate words need not be fully paired.
\end{lemma}

\begin{proof}
We specify the local rules used here. On a nonmonotone triple of
distinct letters whose largest and smallest differ by more than two,
$K$ interchanges those two extremes. On a nonmonotone triple $(u,v,w)$
of spread two it gives $(w,u,v)$ if $|u-v|=2$ and $(v,w,u)$ if
$|v-w|=2$. The move $F$ interchanges an initial $0,1$ or $1,0$.
In a displayed string of letters $K_i$ acts on the triple starting
at position $i$, counted from one within that string.

At each block boundary the two runner diagrams agree. Indeed, starting
with the same diagram, the two additions of content $j$ in a block
must use the same cell, since addable cells have distinct contents.
Thus a fully paired word amounts to an order of growing $\mu$ by cells
and an independent choice of sign at each cell.

We induct on $|\mu|$. The empty word needs no move and $F$ connects
the two words of one block. For larger $\mu$, fix a removable cell
$X$ and a sign. All fully paired words with this prescribed final
block are connected by induction on $\mu\setminus\{X\}$. The paths
lift by appending the fixed block, since each prefix path ends at the
same pair of runner diagrams throughout. It remains to connect the
possible choices of signed final cell.

Suppose first that $X,Y$ are distinct removable cells, with $X$ below
and to the left of $Y$. Put $x=\operatorname{ct}(X)$ and
$y=\operatorname{ct}(Y)$. The diagram $\mu\setminus\{X,Y\}$ has
a removable cell $Z$ with content $z$ strictly between $x$ and $y$.
This follows from Lemma~\ref{lem:corner}.

Choose the same fully paired prefix up to
$\mu\setminus\{X,Y,Z\}$. Abbreviate the six letters by
\[
 a=2x,\quad b=2x+1,\quad C=2z,\quad D=2z+1,\quad
 e=2y,\quad f=2y+1.
\]
Each arrow is an ordinary interchange of extremes. In fact the order
is $a<b<C<D<e<f$, and the triples used in the display all have
spread at least three even when these six letters are consecutive.
\[
\begin{aligned}
 CDabef &\xrightarrow{K_1} CaDbef
         \xrightarrow{K_3} CaDebf
         \xrightarrow{K_1} CDaebf\\
        &\quad \xrightarrow{K_4} CDaefb
         \xrightarrow{K_2} CDeafb
         \xrightarrow{K_3} CDefab,\\
 DCbafe &\xrightarrow{K_3} DCbfae
         \xrightarrow{K_2} DCfbae
         \xrightarrow{K_1} DfCbae\\
        &\quad \xrightarrow{K_4} DfCbea
         \xrightarrow{K_3} DfCeba
         \xrightarrow{K_1} DCfeba,\\
 CDbaef &\xrightarrow{K_3} CDbeaf
         \xrightarrow{K_2} CDebaf
         \xrightarrow{K_4} CDebfa
         \xrightarrow{K_3} CDefba .
\end{aligned}
\]
These interchanges preserve legal growth. Adjacent additions on
different runners commute. On one runner, two consecutive comparable
additions must be a covering pair of cells, whose letters differ by
two, so an interchange of spread at least three cannot reverse them.
The three paths connect respectively the choices
$(Y,+)$ to $(X,+)$, $(Y,-)$ to $(X,-)$, and $(Y,+)$ to $(X,-)$.
This connects all four choices for any two distinct removable cells.

Finally suppose there is just one removable cell. Then $\mu$ is a
rectangle. If its width is at least two, take the cell immediately
to the left of its last cell as the penultimate cell. This is possible
because it becomes removable upon deleting the last cell. Subtracting
twice the content of that penultimate cell from the last four letters,
we have the two spread-two moves
\[
 (1,0,2,3)\xrightarrow{K_1}(0,2,1,3)
           \xrightarrow{K_2}(0,1,3,2).
\]
The middle word adds the two cells on runner $0$ and then on runner
$1$, each time from left to right. Hence the two final signs are
connected. For a rectangle of width one, transpose both runner
diagrams and exchange the runners. This sends $q_i$ to $1-q_i$,
preserves the displayed rules for $K$ and $F$, and exchanges the
block signs. The preceding case applies after this transformation.
This completes the induction.
\end{proof}
\begin{lemma}[Separated shuffles]\label{lem:shuffle}
Let $P$ be fully paired and let $PUV$ be legal. Suppose that every gap
in $V$ exceeds every gap in $U$ by at least two. All words obtained by
shuffling $U$ and $V$ after $P$, preserving each of their internal
orders, are equivalent under $K,F$.
\end{lemma}

\begin{proof}
Only disjoint sets of blocks are used by the two tails, so every
shuffle is legal. Paths on a prefix lift after appending a fixed
suffix, since the moves preserve the terminal runner diagrams.
We induct on the total length, including $P$.
An empty tail gives the claim immediately. Otherwise, by induction all
shuffles ending in the last letter of $U$ are connected, and likewise
all ending in the last letter of $V$. We need a connection between
these two sets.

First suppose $U$ has a descent. Take its rightmost descent. If it
is not at the end, the next comparison is an ascent, so the local $K$
rule moves the descent one step to the right. In fact both versions of
$K$ send the comparisons $>,<$ to $<,>$ without increasing the last letter of
the triple. The increasing suffix after it therefore stays increasing.
Repetition gives $U'$
ending in $g,x$ with $g>x$. These moves can be made both in $PUV$
and in $PVU$, acting on the contiguous copy of $U$ in each. They
preserve the multiset of letters in that tail. If $y$ ends $V$, then
$x<g<y$ and $y-x\geq 3$. Write $U'=U_0gx$ and $V=V_0y$. The bridge is
\[
 P U_0 V_0 gxy\ \longleftrightarrow\ P U_0 V_0 gyx.
\]
On each side the shorter-prefix induction connects the displayed shuffle to the contiguous
representative with the same last letter. Applying the inverse moves in the
two contiguous copies proves the claim for $U,V$.
For an ascent in $V$ the reflected argument moves the rightmost
ascent to the end without decreasing the last letter of each affected
triple. It then uses $gyx\longleftrightarrow gxy$ with $x<g<y$. We may therefore take $U$ strictly
increasing and $V$ strictly decreasing.

Write $e,f$ for their respective last gaps, with $f\geq e+2$.
A terminal gap occurs either once or twice, since the letters are
strictly monotone and there are only two colors. Delete its entire
terminal run from each word to obtain $L,R$, respectively. The gaps
of $L$ are strictly below $e$ and those of $R$ strictly above $f$.
Immediately after $P$, block $e$ is empty and block $f-1$ is full.
Indeed $L$ does not change block $e$, which must accept a bead, and
$R$ does not change block $f-1$, which must release one. All blocks
after $P$ have occupancy zero or two. There is consequently an $h$
with $e<h<f$ and occupancies $B_{h-1}=0$, $B_h=2$, by taking the first full block after $e$.
This is a removable cell of content $h$ on both runners.
By Lemma~\ref{lem:fully-paired} we may arrange $P=P'H$, where $P'$
is fully paired and $H=(2h,2h+1)$ in either order. We undo this change of prefix at the end, keeping the desired suffix fixed.

Suppose first that neither terminal gap occurs twice, and write
$x,y$ for the last letters. On the shorter prefix, the following
applications of induction make $H$ available as a witness.
\[
 P'HLR\sim P'HRL\sim P'RHL\sim P'LRH .
\]
Here the first shuffle uses the paired prefix $P'H$, the second
shuffles $H$ and $R$ before $L$, and the third shuffles the two
words $L$ and $RH$ after $P'$. The separation for the third shuffle
holds because every gap in $L$ is at most $e-1$ and every gap of
$RH$ is at least $h$. Even when $h=e+1$ or $h=f-1$, the gaps of
$H$ differ by at least two from those of both shortened tails.
Append $xy$ throughout. The last letter of
$H$ is strictly between $x$ and $y$, hence $K$ swaps $x,y$. Reversing
the prefix transformations with $yx$ appended completes the connection.

If only $e$ occurs twice, the last two letters of $U$ are $x'=2e$
and $x=2e+1$. With $H=(2h,2h+1)$ use the same prefix transformations
with $x'xy$ appended. The triple $(2h,2h+1,x')$ changes to
$(2h,x',2h+1)$ because its spread is at least three.
The last three letters are now $2h+1,x,y$ and $K$ interchanges $x,y$.
Undoing the changes before these two letters gives the desired
connection. If only $f$ occurs twice, take $H=(2h+1,2h)$, write the
last two letters of $V$ as $y'=2f+1$, $y=2f$, and append $y'yx$.
The triple $(2h+1,2h,y')$ changes to $(2h+1,y',2h)$ and the same
argument applies.

Suppose finally that both terminal gaps occur twice. Write $U^0=U$
and let $U^1$ reverse just the last two letters. Define $V^0,V^1$
in the same way. We claim that $PU^0\sim PU^1$.
In $U^0$ take the longest terminal sequence $A$ of doubled gaps
$d,d+1,\ldots,e$, and write $U^0=DA$. The gap $d-1$ cannot occur in
$D$. In fact the initial occupancy of block $d-1$ after $P$ is zero
or two, and just before the double at $d$ it is two. The number of
arrivals at gap $d-1$ is therefore zero or two, and two would
contradict maximality of $A$. Thus $D$ is separated from $A$.
By induction, since $V$ is nonempty, $PDA\sim PAD$.
The fully paired prefix $PA$ permits reversal of its last two letters
by Lemma~\ref{lem:fully-paired}. Shuffle back to obtain $PU^1$.
For $V$, take the longest terminal sequence of doubled gaps
$d,d-1,\ldots,f$. Block $d$ is empty just before the double at $d$,
so the number of departures across $d+1$ before it is zero or two.
The same proof gives $PV^0\sim PV^1$.

For $i,j\in\{0,1\}$ denote the classes of shuffles of $U^i,V^j$
after $P$ ending in the first and second tail, respectively, by
$X_{ij}$ and $Y_{ij}$. Each is well defined by the shorter-prefix
induction. Using the representative $PV^jU^i$ allows $j$ to vary
in $X_{ij}$, and $PU^iV^j$ allows $i$ to vary in $Y_{ij}$.
If $i=1$ or $j=1$, the final descent or ascent gives
$X_{ij}=Y_{ij}$ by the first argument. Hence
\[
 X_{00}=X_{01}=Y_{01}=Y_{11}=X_{11}=X_{10}=Y_{10}=Y_{00}.
\]
This completes the induction.
\end{proof}

\begin{example}[A separated shuffle]\label{ex:shuffle}
The prefix $P=(0,1)$ leaves the one-cell diagram on each runner. The letters $-2$ and $3$ have
gaps $-1$ and $1$. In this case the separation lemma takes the form
\[
 (0,1,-2,3)\ \xrightarrow{K_2}\ (0,1,3,-2).
\]
The letter $1$ witnesses the swap because $-2<1<3$. The two new cups are on the disjoint intervals $[-2,-1]$ and $[0,1]$.
\end{example}
\section{An outer-arc normal form}\label{sec:normal}
For a terminal matching $M$ write $[a,b]$, $a<b$, for an arc
joining blocks $a,b$. It is \emph{outer} if no other arc contains
it. The empty initial diagram and the local drawings show that
these intervals are disjoint or nested. In particular the outer
intervals have disjoint sets of blocks. Say a word is
\emph{supported on} $[a,b]$ when each of its gaps belongs to
$\{a+1,\ldots,b\}$. Such a word touches only these blocks.
The width of $[a,b]$ is $b-a$. Once a paired prefix is chosen, the \emph{trace} of an interval
is the projection of the remaining suffix onto the gaps of that interval. A paired prefix
leaves every block full or
empty, a condition we call flat.

\begin{theorem}[Separation of outer intervals]\label{thm:nf}
Every recording tableau is equivalent to a word consisting of a
fully paired prefix followed by a shuffle of traces, one supported
on each outer interval of its terminal matching. In each trace,
started on the flat configuration, the resulting arcs are exactly
the arcs in that interval. Any ordering or interleaving preserving
the order within each trace is possible, with the same paired prefix.
In particular a tableau with no open paths is equivalent to a fully
paired word.
\end{theorem}

\begin{proof}
The traces are projections of the suffix in the resulting representative.
The prefix and traces need not be unique.
The assertion about shuffles follows from Lemma~\ref{lem:shuffle}.
For several traces, separate the leftmost from all the others,
keeping their mutual order, and repeat. To rearrange the other traces
one may keep the leftmost at the end, appending it to every step
of the rearrangement. The assertion about the resulting arcs follows
from flatness and disjointness. Each trace is nonempty because the
two endpoints have to be created.

Induct on the word length $n$, starting at zero. Normalize the prefix
of length $n-1$ by induction, keeping the last step. By
Lemma~\ref{lem:port-transport} this does not change the matching just
before the last step. We describe how the last step acts on the
outer intervals of that matching.

A new cup is either inside an outer interval or is itself a disjoint
new outer interval. A shift inside an unchanged outer interval is
harmless, as is a shift extending an outer interval. Joining two
disjoint outer arcs enlarges their union to a single interval.
In every such case one simply assigns the last letter to the new
or enlarged trace or to the unchanged containing trace. When two
traces combine, retain their given interleaving. This includes any
operation strictly inside an unaffected outer arc.

If the last step closes an outer arc $[k-1,k]$, that trace consists
of one letter. Indeed it uses just gap $k$, and going from flat to
two singletons at that gap requires exactly one transfer when no
other gap is used. The trace and the final step form a pair.
First collect the one-letter trace at the end of the prefix. Regard it
and the closing step as one word supported on $[k-1,k]$. Move this
word to the front of the tails by the successive shuffles used at the
start of the proof, separating the intervals on its left and on its
right in turn.
The paired prefix is thereby extended and the other traces are intact.

The only remaining possibilities shorten an outer interval at
one of its ends. This follows also by inspecting the two consecutive
endpoints used by a cap. Two right endpoints belong to nested arcs,
as do two left endpoints. A right endpoint followed by a left one
joins disjoint arcs, and a left endpoint followed by a right one
closes their arc. For nested arcs affected at the outer level, the
outer interval shortens and some previously enclosed arcs can become outer. For instance,
joining the right endpoints of $[a,k]$ and $[c,k-1]$ with $a<c<k-1$ leaves the arc $[a,c]$.

Suppose the assertion fails at length $n$. For every equivalent
word the last step must then be one of the shortening operations.
Choose a representative minimizing the width of the old outer
interval it shortens. By reflecting the blocks, complementing
occupancy and exchanging runners, we may suppose that its right
end is shortened. This symmetry sends $q$ to $1-q$, interchanges
left and right, and preserves all the assertions and moves. In
particular it induces a width-preserving bijection of representatives
with those of the reflected class, so the minimum is unchanged.
Write the interval as $[a,k]$. The final letter $z$ has gap $k$.
Before $z$ the counts at $k-1,k$ are either $(2,1)$ for an inward
shift or $(1,1)$ for a join of two right endpoints. In either case
block $k$ ends full.

Normalize the prefix and collect the trace $U$ of $[a,k]$ immediately
before $z$. These changes do not alter the chosen interval.
On $[a,k]$ the configuration before $U$ is flat. Only gaps
$a+1,\ldots,k$ occur in $U$. Exactly one letter of $U$ has gap $k$,
since block $k$ ends the trace with one bead and never loses a bead
during the trace. Necessarily $a<k-1$. For an interval of width
one its only step creates a cup and the next step there closes it.

Now consider the whole subword $Uz$, including the new step.
Its largest two letters are exactly the two letters at gap $k$,
one of each color. If the subword is increasing, these two
letters are consecutive at the end. Otherwise move its rightmost
descent to the end by $K$ as in the shuffle lemma. This operation
takes place entirely in $Uz$ and preserves its multiset of letters.
If the new last letter has gap $k$, the preceding letter, being
larger, must also have gap $k$. Thus either we have two consecutive
terminal steps at $k$ or the final step has gap $d<k$.

In the terminal-pair case we have a consecutive cup and cap.
The cup is outer since the earlier steps of the changed subword
have no gap $k$, the subword starts flat on $[a,k]$, and all
other traces are disjoint.
The closure case above applies. Otherwise, just before the new
last step at $d$, block $k$ is already full. All paths made by the
changed local trace are confined to $[a,k]$, since it started flat
there and uses only those blocks. The other traces are disjoint from this
interval, and the full block $k$ has no port. Thus any outer interval shortened
by the new last step is contained in $[a,k-1]$. Its width is strictly
smaller. This contradicts the choice in either case and proves
the induction.
\end{proof}

\begin{corollary}[Absorption]\label{cor:abs}
If the path of the first letter of $T$ closes, reversing the colors
of its loop gives a tableau equivalent to $T$.
\end{corollary}
\begin{proof}
Stop just before the step closing that path. Until then it is
outer. Indeed it starts as the only cup, and no operation can put
an existing outer path inside another one while keeping it open.
An adjacent cup cannot surround it. A join involving it retains
an outer path. A join of two disjoint arcs uses consecutive endpoints,
so cannot cover an intervening outer path. A nested join can only
shorten the containing interval. Thus the two ends just before
closure form an outer arc $[k-1,k]$.

On this shorter prefix the reversal in the statement reverses
precisely this open path. Normalize the prefix by
Theorem~\ref{thm:nf}. Apply the very same moves to the reversed
prefix, using Lemma~\ref{lem:port-transport}. In both prefixes the
trace at $[k-1,k]$ consists of a single letter. Put it last.
The prefixes now agree except for the color of this letter.
The closing step takes the bead left at the source by the cup and therefore has the opposite
color. Restoring it on each side produces the two orders of one pair
at gap $k$. Shuffle that pair just after the fully paired prefix
on both sides. Lemma~\ref{lem:fully-paired} connects the two
resulting paired prefixes with the other traces fixed. Every step
lifts after appending the original suffix beyond the closing step,
because the loop reversal has identical shape at closure.
This argument transports an open path only up to the time of
closure. It never assumes transport of a specified closed loop.
\end{proof}

\begin{proposition}[Which paths can be first]\label{prop:outer}
For a fixed $\sim$-class the arcs which can carry the first letter
are exactly the outer arcs of its terminal matching.
\end{proposition}
\begin{proof}
Necessity follows from the outer-path observation in the preceding
proof. For sufficiency induct on length. With two or more outer
arcs, use the normal form with the chosen trace first after the
paired prefix. Apply induction to the prefix ending with that
trace, which is shorter because the remaining traces are nonempty.
They use disjoint blocks, so the chosen path survives upon appending
them.

Suppose there is only one outer arc. We trace paths by their labelled
edges. A nested join can shorten the endpoint interval while retaining
every edge of an earlier path. If the final outer path contains an outer
path of the prefix before the last letter, apply induction to that path
and append the same letter. The gluing depends only on the terminal
matching and the last step. This situation always occurs unless
the last step creates the only arc from a flat configuration.
Indeed an untouched outer path stays outer, an outer path involved
in a join of distinct paths stays in the joined outer path, and
closing two adjacent matched ports cannot release a nested path.
A shift also preserves an outer ancestor. A new cup has adjacent
endpoints and cannot enclose any previously existing arc.

In the remaining case the shorter tableau can be made fully paired.
If it is empty we are done. Otherwise write the word as $P H z$,
where $H$ is its last pair at gap $h$ and $z$ creates the cup at
gap $j\ne h$. If $|h-j|\ge2$, shuffle $z$ before $H$ and apply
induction to $Pz$. If $j=h+1$, orient $H$ in descending order by
Lemma~\ref{lem:fully-paired}. Subtracting $2h$ gives
$102\mapsto021$ or $103\mapsto130$. In the new triple all three
letters lie on the final open path, by the port table.
The first of the three creates a cup. Apply induction to the
prefix ending at that cup and restore the last two steps.
Reflection gives $j=h-1$. This proves sufficiency.
\end{proof}

\begin{example}[Absorbing a sign change]
The loop of Example~\ref{ex:loop} closes at step four. Its reversal is realized without an unrestricted sign change by
\[
 (1,3,0,2)\xrightarrow{K_1}(1,0,3,2)
 \xrightarrow{F}(0,1,3,2)\xrightarrow{K_2}(0,2,1,3).
\]
The middle two words are fully paired. The original loop of length four has been replaced there by two loops of length two.
\end{example}
\section{Insertion fibres and the domino invariant}\label{sec:class}
On the common singleton blocks of a pair $(P,Q)$ put the terminal
matchings $M_P,M_Q$. Each matching joins opposite colors. Their
union, keeping both copies of a common edge, is a disjoint union of
alternating circuits. Call a circuit \emph{active} when it contains
at least one outer arc of $M_Q$. To reverse a circuit, complement
all colors on the paths belonging to its arcs in the two tableaux.
Every terminal singleton on the circuit is then complemented in both
tableaux. Thus the two new shapes agree. The terminal counts, the
matchings and all incidences of letters with the paths in each
diagram are unchanged. Reversals are commuting involutions with
disjoint terminal supports. Every nonempty collection changes the
common shape, since it changes the occupied site in every block
on those circuits. For any set $S$ of circuits let $R_S$ denote the
simultaneous reversal of its members.

McGovern's intersection formula \cite[Lemma~3.1]{McGovern}
uses corresponding extended cycles in cells. Here the permitted
moves restrict the reversal to active circuits. We also need
connectivity within each fibre and the precise adjacencies between
different fibres.
\begin{proposition}\label{prop:product}
Fix $G(x)=(P,Q)$, let $C$ be the $\sim$-class of $Q$ and let
$\mathcal A$ be the set of active circuits. Then
\begin{equation}\label{eq:product}
 \{G(y):y\mathrel{\Drel} x\}=
 \coprod_{S\subseteq\mathcal A}
 \{R_S(P,T):T\in C\}.
\end{equation}
Each summand is a single $\Erel$-class under $G^{-1}$. Between
distinct summands a first sign change is possible precisely when
the indexing subsets differ in one circuit.
\end{proposition}
\begin{proof}
By \eqref{eq:lift}, $\{(P,T):T\in C\}$ is exactly the image of one
$\Erel$-class. Fix $S\subseteq\mathcal A$. By Lemma~\ref{lem:port-transport},
reversal by $R_S$ transports every $K,F$ path in this class to a path
with the same move indices. Hence each summand is connected.
Conversely, take any $K,F$ path starting in that summand. The insertion
tableau is fixed along the path and the terminal recording matching is
unchanged. Thus the same circuits are identifiable at every vertex.
Applying $R_S$ at every vertex gives a path starting in $\{P\}\times C$,
so its endpoint also lies there. Reversing back proves that the summand
contains the entire $\Erel$-class. In particular the union is stable under $K$.

By Lemma~\ref{lem:frontier} a first sign change either reverses
a closed loop of the recording tableau or reverses an alternating
circuit. The first change stays in its summand by
Corollary~\ref{cor:abs}. In the second case the first edge lies on
an outer path, so the circuit belongs to $\mathcal A$. This proves
stability under $J$ and hence one inclusion.

Conversely, in any one of the displayed summands choose an outer arc
of an assigned active circuit. By Proposition~\ref{prop:outer} and
\eqref{eq:lift} we may reach a recording tableau with its first
letter on that arc. Applying $J$ then reverses exactly the assigned
circuit. For a circuit $c$ and initial subset $S$ the new index is
$S\mathbin{\triangle}\{c\}$, the symmetric difference. All moves used are in $\Drel$. Starting at the empty subset we can therefore reach
each summand, and connectedness gives every member of it. Distinct subsets
differ on at least one terminal block, so their shapes are distinct.
Thus the summands are exactly the insertion fibres, and the moves between
them are precisely the asserted cube edges.
\end{proof}

\begin{theorem}[Insertion fibres in type $B$]\label{thm:m2}
For every $n$ and all $x,y\in W_n$,
\[
 x\mathrel{\Erel}y
 \quad\Longleftrightarrow\quad
 x\mathrel{\Drel}y\quad\text{and}\quad P^0(x)=P^0(y).
\]
In type $B_n$ with $0<b<a$, two elements are
in the same left molecule precisely when their inverse words are
$\Erel$-equivalent.
\end{theorem}
\begin{proof}
The forward implication follows from \eqref{eq:lift} and the fact that $F$ is a restriction of
$J$. In equation~\eqref{eq:product} the only summand
with insertion tableau $P$ is the summand for $S=\varnothing$.
That summand is precisely the required $\Erel$-class.
The identification with molecules follows from Proposition~\ref{prop:graph}.
\end{proof}

\begin{example}[An inactive circuit]\label{ex:nested}
For $x=(1,2,-4,-3)$ the two quotient words agree and equal $(1,3,-1,0)$. In either tableau the
cup at gap $0$ first expands to the right and then to the left. A second cup forms at gap $0$.
Thus both matchings have arcs $[-2,1]$ and $[-1,0]$.
\begin{center}
\begin{tikzpicture}[x=1.5cm,y=1cm,every node/.style={font=\small}]
\foreach \i/\j in {0/-2,1/-1,2/0,3/1}{
 \fill[ink] (\i,0) circle (1.8pt);
 \node[fill=white,inner sep=.5pt] at (\i+.21,0) {$\j$};}
\foreach \a in {-1,1}{
 \draw[tealpath,thick] (0,0) .. controls (0,1.6*\a) and (3,1.6*\a) .. (3,0);
 \draw[rustpath,thick] (1,0) .. controls (1,.65*\a) and (2,.65*\a) .. (2,0);}
\node at (-.5,.7) {$Q$}; \node at (-.5,-.7) {$P$};
\node[text=tealpath,anchor=west] at (3.5,.4) {Outer circuit, active};
\node[text=rustpath,anchor=west] at (3.5,-.4) {Inner circuit, inactive};
\end{tikzpicture}
\end{center}
The outer circuit uses the first three letters on each side, so that $Jx=(-1,2,-4,-3)$ has
both quotient words equal to $(0,2,-2,0)$. Reversing only the inner circuit would give
$(1,3,-1,1)$ on each side. This is the pair for $(1,4,-3,2)$, which Proposition~\ref{prop:product} excludes from the signed class of $x$. Thus even when both matchings coincide, the number of circuits can
exceed the dimension of the cube.
\end{example}

\begin{example}[A square in rank four]\label{ex:active-square}
Let $i,j\in\{0,1\}$, $\ell=-1-i$ and $r=3-j$. In quotient words put
\[
  P_{ij}=(0,1,\ell,r),\qquad
  Q^A_{ij}=(1-i,\ell,i,r),\qquad Q^B_{ij}=(1-j,r,j,\ell).
\]
In all three tableaux the singleton blocks $-2,-1,0,1$ have colors
$(i,1-i,j,1-j)$ in that order. Each matching pairs $-2$ with $-1$
and $0$ with $1$. For either recording tableau the union with the
insertion matching has two active circuits, denoted by
$A$ on the left pair of blocks and $B$ on the right.
In $Q^A_{ij}$ the first three steps form the path of $A$, whereas in
$Q^B_{ij}$ they form the path of $B$.

The diagram shows each insertion tableau, its shape and the signed
words $x^A,x^B$ with $G(x^s)=(P_{ij},Q^s_{ij})$ for $s=A,B$.
A bar denotes negation. Each horizontal edge applies $J$ to the
$A$ words and each vertical edge applies $J$ to the $B$ words.
\begin{center}
\begingroup
\definecolor{squareA}{RGB}{0,102,106}
\definecolor{squareB}{RGB}{154,69,22}
\definecolor{squareInk}{RGB}{39,53,69}
\newcommand{\squarevertex}[7]{%
  \begin{scope}[shift={(#1,#2)}]
    \begin{scope}[shift={(-2.65,.78)},x=.39cm,y=-.39cm,
      draw=squareInk,line width=.55pt,every node/.style={font=\small}]
      \draw[fill=squareInk!5] (0,0) rectangle (1,2) node[midway] {$1$};
      \draw[fill=squareInk!5] (1,0) rectangle (2,2) node[midway] {$2$};
      \ifnum#3=0
        \draw[fill=squareA!13] (0,2) rectangle (2,3)
          node[midway,text=squareA] {$3$};
      \else
        \draw[fill=squareA!13] (0,2) rectangle (1,4)
          node[midway,text=squareA] {$3$};
      \fi
      \ifnum#4=0
        \draw[fill=squareB!13] (2,0) rectangle (4,1)
          node[midway,text=squareB] {$4$};
      \else
        \draw[fill=squareB!13] (2,0) rectangle (3,2)
          node[midway,text=squareB] {$4$};
      \fi
    \end{scope}
    \node[anchor=west,inner sep=0pt] at (-.79,.54)
      {$P_{#3#4}\quad #5$};
    \node[anchor=west,inner sep=0pt] at (-.79,.00)
      {$\textcolor{squareA}{x^A}=(#6)$};
    \node[anchor=west,inner sep=0pt] at (-.79,-.54)
      {$\textcolor{squareB}{x^B}=(#7)$};
  \end{scope}}
\begin{tikzpicture}[every node/.style={font=\small}]
  \squarevertex{-3.45}{0}{0}{0}{(4,2,2)}
    {2,\bar3,\bar1,4}{3,4,2,\bar1}
  \squarevertex{3.45}{0}{1}{0}{(4,2,1,1)}
    {\bar2,\bar3,\bar1,4}{2,4,\bar1,\bar3}
  \squarevertex{-3.45}{-3.16}{0}{1}{(3,3,2)}
    {2,\bar4,\bar3,\bar1}{\bar3,4,2,\bar1}
  \squarevertex{3.45}{-3.16}{1}{1}{(3,3,1,1)}
    {\bar2,\bar4,\bar3,\bar1}{\bar2,4,\bar1,\bar3}
  \foreach \yy in {0,-3.16}
    \draw[<->,squareA,line width=.7pt] (-1.21,\yy) -- (.36,\yy)
      node[midway,above] {$A$};
  \foreach \xx in {-3.45,3.45}
    \draw[<->,squareB,line width=.7pt] (\xx,-.96) -- (\xx,-2.20)
       node[midway,right] {$B$};
\end{tikzpicture}
\endgroup
\end{center}
The two witnesses at each vertex are joined by
$K_1,F,K_2,K_1$ in that order. In fact the recording class consists
of the two displayed $Q$ words and the four concatenations of
$01$ or $10$ with $(\ell,r)$ or $(r,\ell)$. On those four words $F$ and
$K_2$ reverse the first and last pairs, respectively.
The only further edges are the $K_1$ moves from $(0,1,\ell,r)$ to
$Q^A_{ij}$ and from $(1,0,r,\ell)$ to $Q^B_{ij}$.

The $A$ witness is even exactly when $i=j$, and the $B$ witness is
even exactly when $i\ne j$. The other four words in the fibre come
in two $F$ pairs of opposite parity. Thus each vertex contributes
three even words, giving a left molecule of size twelve in $D_4$
after inversion. To locate this molecule in the classical picture, note
that $K_1$ takes $x^A_{00}$ to the involution $(-3,2,-1,4)=us_2u$.
Numbering $(u,s_1,s_2,s_3)$ by $(1,2,3,4)$ places it in the left cell
$C(14,a,1)$ of \cite[Section~4, Figure~8 and Proposition~4.2]{Johnson}.
The square displays how its twelve-element molecule is assembled from
four insertion fibres.
\end{example}

\section{Canonical labels and molecule sizes}\label{sec:labels}
\subsection{A nonrecursive recording coordinate}
We give a finite rank test for choosing a representative. Its size can grow with
the shape. It uses only the two runner diagrams, the matching and
binary or ternary rules on letters. In particular it uses no cell
partition, Kazhdan--Lusztig polynomials, smaller-rank molecule
labels or paths in a Coxeter group.

Fix the two runner diagrams $\alpha_0,\alpha_1$ and the matching
$M$ of a tableau $T$. Form the list $\mathcal W$ of all words
obtained by independently ordering the cells of the two diagrams
compatibly with left and upper neighbors, then interleaving the
orders and writing $2(c-r)+e$ for each cell on runner $e$.
Keep exactly the words with matching $M$ by the four port rules.
The list contains the word of $T$. We order it as follows.
Give priority to words consisting of a fully paired prefix and
one contiguous trace per outer interval in left-to-right order.
For such words prefer the longest possible paired prefix in this
description. Break ties by lexicographic order of integer letters,
using lexicographic order also on the remaining words. These are
finite tests on a word and its cuts.

Let $e_w$ be the coordinate column of $w$ in this list.
Build a rational matrix $A$ with the following columns, including
all contexts for which both words belong to $\mathcal W$.
\begin{itemize}
\item Include $e_{01v}-e_{10v}$.
\item For any $a<b<c$ with $c-a>2$ include
$e_{uacbv}-e_{ucabv}$ and $e_{ubacv}-e_{ubcav}$.
\item For $b=a+1$, $c=a+2$ include
$e_{uacbv}-e_{ubacv}$ and $e_{ucabv}-e_{ubcav}$.
\end{itemize}
Here $u,v$ are arbitrary strings, and the notation concatenates
letters even when they are negative. Repeated columns may be dropped.
To reduce the matrix one can first identify all words differing
only by a rearrangement of a fully paired prefix with fixed runner
shape, or by shuffles as in Lemma~\ref{lem:shuffle}.
Equivalently one may add the corresponding difference columns to
$A$. They do not change its span. When rows are identified, one keeps the first original word
in each group and its multiplicity. The rank and size formulas below refer to the original
list and matrix.

Define $\sigma(T)$ to be the domino tableau with the first word
$w$ in the prescribed order satisfying
\begin{equation}\label{eq:rank}
 \rank [\,A\mid e_T-e_w\,]=\rank A .
\end{equation}
In this formula $e_T$ denotes the column of the word of $T$.
One may take ranks by largest nonzero minors, with rank zero for
an empty column set. Thus the formula uses only finite lists and
arithmetic. Its output is a single separated domino tableau.
For example, if there are no singleton blocks, this simply chooses
the first fully paired tableau of the specified shape.

\begin{lemma}\label{lem:coordinate}
Two tableaux have equal $\sigma$ precisely when they are
$\sim$-equivalent.
\end{lemma}
\begin{proof}
The two runner shapes and matching stay fixed under the operations by the letter rules and Lemma~\ref{lem:port-transport}.
Each column of $A$ is an edge difference and every allowed move
gives one of these columns up to sign. By the incidence-space
description of Section~\ref{sec:circle-input},
$e_T-e_w$ is in the column span precisely when $T\sim w$.
This is \eqref{eq:rank}. By Theorem~\ref{thm:nf} some word passing the test
has the preferred separated form. Equality of the selected tableaux
itself implies equality of the input shapes and matchings, so there
is no ambiguity between different lists.
\end{proof}

The matrix $A$ is an oriented incidence matrix of the recording graph
restricted to the list $\mathcal W$. The rank test selects a component
representative and still requires a list of candidate tableaux. One can
equivalently take the first member of each component directly. The same
lists serve for every choice of insertion tableau of the given shape.

The component representative chosen here uses the full list.
A recursive construction by deleting the largest label is given in
Section~\ref{sec:branch}.

\subsection{Canonical orientation and parity}
For a signed word $x$ compute $(P,Q)=G(x)$. In every active circuit
orient the least block (in the ordinary order on $\mathbb Z$) to
have color zero, reversing the circuit if necessary. Leave all
other circuits unchanged. Denote the result by $(P_*,Q_*)$ and put
\[
             \mathcal I(x)=(P_*,\sigma(Q_*)).
\]
This definition only involves the original pair of domino tableaux
and the formula above. In particular the choice of active circuits
requires no search for witnesses.

\begin{theorem}[The even signed group]\label{thm:m3}
For all $x,y\in W_n$ we have $x\mathrel{\Drel}y$ if and only if $\mathcal I(x)=\mathcal I(y)$.
For $n\ge4$ the left molecules in type $D_n$ are precisely the even parts of these signed
classes on inverse words. In particular $\mathcal I(w^{-1})$ is a complete domino label for
the left molecule of $w\in W_n^+$.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:product} the canonical orientation chooses
the same insertion tableau throughout a $\Drel$-class and a single
$\sim$-class of recording tableaux. Thus $\mathcal I$ is constant.
Conversely, if two invariants agree, the oriented pairs have the
same insertion tableau and equivalent recording tableaux by
Lemma~\ref{lem:coordinate}. They are connected by
\eqref{eq:lift}. Both orientation changes were possible inside the
respective $\Drel$-classes by Proposition~\ref{prop:product}.
The two original words are consequently $\Drel$-equivalent.
Applying Proposition~\ref{prop:graph} gives the promised test
\[
 w\text{ and }z\text{ lie in one left molecule of }D_n
 \quad\Longleftrightarrow\quad
 \mathcal I(w^{-1})=\mathcal I(z^{-1})
 \qquad(w,z\in W_n^+).
\]
The cube assertion is Proposition~\ref{prop:product}.
\end{proof}

By \eqref{eq:spin} a pair in \eqref{eq:product} belongs to the even part
exactly when $v(P)+v(Q)$ is divisible by four, with $P,Q$ here denoting
the two tableaux of that pair. Compare \cite[Corollary~4.1.4]{PMG}.

\begin{corollary}[Labels and sizes]\label{cor:count}
For a domino shape $\lambda$ of size $2n$ and a noncrossing matching
$M$ of its singleton blocks into opposite colors, denote the list and
matrix above by $\mathcal W_{\lambda,M}$ and $A_{\lambda,M}$.
Put
\[
 d_{\lambda,M}=|\mathcal W_{\lambda,M}|-\rank A_{\lambda,M}.
\]
There are exactly $d_{\lambda,M}$ distinct recording labels at this
shape and matching. For type $B_n$ in the range of
Theorem~\ref{thm:m2}, every pair $(P,S)$ with $P$ any standard
domino tableau of shape $\lambda$ and $S$ one of these labels
occurs once as a left-molecule label, across all $\lambda,M$.
In type $D_n$ with $n\ge4$ retain precisely those pairs for which the active
circuits of $M_P\cup M$ have color zero at their least blocks.
Every retained pair occurs once.

If $m$ is the number of words passing the rank test with the given
label $S$ and $k$ is the number of active circuits, the corresponding
type $B$ molecule has size $m$. The type $D$ molecule of a retained
pair has size $2^{k-1}m$, including when $k=0$.
\end{corollary}
\begin{proof}
By the incidence rank formula \cite[Theorem~8.3.1]{GodsilRoyle},
$d_{\lambda,M}$ counts the components of the recording graph on
the specified list. Lemma~\ref{lem:coordinate} gives one label per
component. The bijection $G$ and \eqref{eq:lift} give the
type $B$ assertion. For a retained pair in type $D$, the full signed
class of the pair has size $2^k m$ by \eqref{eq:product}. The
fixed-point-free involution $J$ on that class interchanges the
two sign parities. In particular the even part is always nonempty
and has the stated size. If $k=0$, the sole fibre is $J$-stable, so $m$ is even. An empty list
contributes no label since both its size and its rank are zero. Canonical orientation and
Theorem~\ref{thm:m3} prove uniqueness and exhaustiveness.
\end{proof}
We can also count the rows needed for all these lists together.
Write $I_n$ for the number of $x\in W_n$ satisfying $x^2=1$, including
the identity, and set $I_0=1$. Each recording tableau occurs in exactly
one list and gives a unique diagonal pair. By the symmetry of $G$,
\[
 \sum_{\lambda,M}|\mathcal W_{\lambda,M}|=I_n,\qquad
 I_1=2,\qquad I_n=2I_{n-1}+2(n-1)I_{n-2}\quad(n\ge2).
\]
Indeed $x(n)=\pm n$ gives the first term. Otherwise there are $n-1$
choices for $|x(n)|$ and two choices of sign, and the return letter is
forced. For $n\ge2$ each vertex has at most $n-2$ neighbors from $K$
and one from $F$. Hence the original matrices have at most
$(n-1)I_n/2$ distinct edge columns in total, counting each edge once.
For instance $I_6=1384$, whereas $|W_6|=2^6\,6!=46080$.

\begin{example}[The case of a single fibre]\label{ex:rank}
For $\lambda=(4,4)$ the runners are both $(2)$ and the terminal matching is empty. The six
words interleave $02$ with $13$. The following path contains all six.
\[
 0123\xrightarrow{F}1023\xrightarrow{K_1}0213
 \xrightarrow{K_2}0132\xrightarrow{F}1032\xrightarrow{K_1}1302 .
\]
For $P=0123$ the corresponding signed words start at $(-4,-3,-2,-1)$ and end at $(3,4,-2,-1)$. The two $F$ steps change the sign of the first letter, and the other three steps are ordinary Knuth moves on these input words.
The five successive differences of coordinate columns are independent, as one sees by taking coordinates along the
path in order. All columns sum to zero, so the matrix has rank five and
$d_{\lambda,\varnothing}=1$. The first fully paired word in lexicographic order is $0123$,
hence this is $\sigma(T)$ for every recording tableau here. For each insertion tableau we have
$m=6$ and $k=0$. The resulting molecule has six elements in type $B_4$ for $b<a$ and three in
type $D_4$.
\end{example}

\begin{example}[The matching at shape $(6,3,3)$]\label{ex:matching}
For shape $(6,3,3)$ consider the following five quotient words.
The four right-hand entries are row numbers after the four possible
$K$ operations, with monotone triples left fixed.
\[
\begin{array}{c|r|cccc}
 &q&K_1&K_2&K_3&K_4\\ \hline
 1&(1,-1,3,0,5,1)&3&3&2&2\\
 2&(1,-1,3,5,0,1)&4&2&1&1\\
 3&(1,3,-1,0,5,1)&1&1&3&4\\
 4&(1,3,-1,5,0,1)&2&5&5&3\\
 5&(1,3,5,-1,0,1)&5&4&4&5
\end{array}
\]
No initial pair permits $F$. Thus these five words form a whole
recording class. The word $(0,1,-1,3,1,5)$ has the same final
shape and the same single arc $[-2,2]$, but is outside this class.
Both it and the first word in the table have three vertical
dominoes. Take
the common insertion tableau $(1,0,-1,3,5,1)$, which has one
vertical domino. The first row and the comparison word respectively give
\[
 x=(2,-6,4,-3,5,1),\qquad y=(-6,2,-3,4,1,5).
\]
Both words are even. The singleton at $-2$ already has color zero,
so canonical orientation fixes both pairs and their recording classes
remain distinct. Thus the matching by itself loses
information needed for type $D$.
\end{example}

\section{Negative letters and the dimension of the cube}\label{sec:statistics}
\subsection{The sign of a circuit reversal}
Let $c$ be any alternating circuit of $(P,Q)=G(x)$. Denote by $e_c$
the common color in the two tableaux at the least block of $c$.
Write $R_c x=G^{-1}(R_{\{c\}}(P,Q))$, using the reversal of
Section~\ref{sec:class} even if $c$ is inactive. Set $\epsilon(e)=1-2e$
for $e\in\{0,1\}$. In the terminology of
\cite[Definition~4.2.3 and Proposition~4.2.4]{PMG}, an up extended cycle
decreases the total vertical count by two and a down extended cycle
increases it by two. The next lemma distinguishes these possibilities
by the color at a single block. Compare also the degree change of an
oriented circle in \cite[Lemma~6.4 and equations~(6.18)--(6.20)]{BS}.

\begin{lemma}\label{lem:sign}
For every alternating circuit $c$ one has
\[
           \negnum(R_c x)-\negnum(x)=\epsilon(e_c).
\]
\end{lemma}
\begin{proof}
First consider a single tableau. For each step of an open path, take
the vertical indicator of the reversed step minus the original one.
At a cup or cap this difference is $\epsilon(e)$, where $e$ is the
color of the left port of that cup or cap. Indeed, for a jump $q=2j+d$
the original indicator is the occupancy of $q-1$. It equals $1-d$
at a cup and $d$ at a cap, which in either case is the left port color.
At a right shift the indicator is always zero, and at a left shift
it is always one.

We claim that the sum along an open path is $\epsilon(e)$ for the color
$e$ of its current left endpoint. This holds at birth and survives
a shift. When a cap joins disjoint arcs their left colors agree, say
they are $e$, since the joined ends have opposite colors. The sum is
$2\epsilon(e)+\epsilon(1-e)=\epsilon(e)$. When the two arcs are nested,
let $e$ be the outer left color. Their left colors are opposite and
the cap has left color $e$, whether the two left or the two right ends
are joined. The surviving left end has color $e$ in either case.
This proves the claim by induction over the steps of the tableau.

The other steps have unchanged vertical indicators. In fact, at a step
outside the path, the colors on its incident ports are unchanged, and
full or empty blocks have no color choice.

Restrict the two noncrossing matchings to $c$ and draw one
above the line and one below. Label colors $0,1$ by
$\vee,\wedge$, respectively. The result is one oriented circle
with $\ell$ cups and $\ell$ caps. If $h$ counts clockwise arcs,
then \eqref{eq:circle-degree}, from \cite[Lemma~2.1]{BSI}, gives $h=\ell-\epsilon(e_c)$.
A clockwise arc has left color $1$. Thus the total change in
the vertical count of the pair is
$2\ell-2h=2\epsilon(e_c)$. Equation~\eqref{eq:spin} gives the claim.
\end{proof}

\begin{theorem}[Distribution over the fibres]\label{thm:negative}
Let $X$ be a full signed $\Drel$-class with set of active circuits $\A$,
and let $k=|\A|$. Write $X_\varnothing$ for the fibre with $e_c=0$ on
all $c\in\A$. For $S\subseteq\A$ put $R_S x=G^{-1}(R_S G(x))$ and
$X_S=R_S X_\varnothing$. Then
\[
 \negnum(R_S x)=\negnum(x)+|S| \qquad(x\in X_\varnothing).
\]
In particular
\[
 \sum_{x\in X}z^{\negnum(x)}
       =(1+z)^k\sum_{x\in X_\varnothing}z^{\negnum(x)}.
\]
If $X_\varnothing$ has $m$ words, of which $h$ are even, then $X_S$
has $h$ even words for $|S|$ even and $m-h$ for $|S|$ odd.
\end{theorem}
\begin{proof}
Proposition~\ref{prop:product} gives the disjoint union of the $X_S$.
Reversing one circuit preserves the least color of every other circuit.
Thus each new reversal from the set $S$ increases $\negnum$ by one, by Lemma~\ref{lem:sign}. The bijection from $X_\varnothing$ to $X_S$
gives the parity statement and multiplies its enumerator by $z^{|S|}$.
Summing over the subsets of $\A$ gives the formula.
\end{proof}

\begin{example}[Two parity distributions]\label{ex:parity}
In Example~\ref{ex:active-square} the fibre of $P_{00}$ is the
canonically oriented one. Its two witnesses have respectively two
and one negative entries. The four remaining words give two of each
count, since the recordings beginning with $01$ have two vertical
dominoes and those beginning with $10$ have none. Thus the fibre
polynomial is $3z+3z^2$ and the full class polynomial is
$3z(1+z)^3$. All four fibres contribute three even words each.

In Example~\ref{ex:matching} the five rows have singleton blocks $-2,2$ of
colors zero and one, respectively. Their unique circuit is active.
The first word has two negative entries and all five rows are linked
by $K$ alone. Reversing the circuit replaces $(1,0,-1,3,5,1)$ by
$(1,0,-2,2,4,0)$ in the insertion tableau, giving shape $(5,3,3,1)$. The polynomial of the signed class is $5z^2(1+z)$.
The reversed fibre contains only odd words and contributes no element
to the type $D_6$ molecule.
\end{example}

\subsection{Possible dimensions}
\begin{theorem}[Sharp dimension bound]\label{thm:dimension}
For signed words of length $n\ge1$ the positive dimensions of the cubes in
Proposition~\ref{prop:product} are exactly $1,\ldots,\lfloor\sqrt n\rfloor$. Dimension
zero occurs if and only if $n$ is even. These assertions concern the
full cubes before the parity restriction.
\end{theorem}
\begin{proof}
Let $k$ denote the dimension. The terminal matching pairs all singletons,
so there are $2L$ singleton blocks for some $L\ge0$. Each active
circuit uses at least two, so $k\le L$. Choose an integer $N>n$ and
restrict to blocks $-N,\ldots,N-1$. These contain all changes,
since at each step the affected range can extend by at most one block
from the initial boundary between $-1$ and $0$. Write
$B_j^0$ for the initial count in block $j$. Each step transfers one bead
one block to the right, whence
\[
        n=\sum_{j=-N}^{N-1} j(B_j-B_j^0).
\]
The $2N$ beads occupy $N-L$ double blocks and $2L$ singleton blocks.
Placing the counts in weakly decreasing order minimizes the weighted sum,
by exchanging any inverted pair. In this minimum the singleton blocks
are $-L,\ldots,L-1$, so
\[
        n\ \ge\ \sum_{j=0}^{L-1}j-\sum_{j=-L}^{-1}j=L^2.
\]

Conversely, take $k\ge1$ with $k^2\le n$. Grow the staircase
$(k-1,k-2,\ldots,1)$ in the same legal order on the two runners,
adding the two copies of each cell consecutively. This gives a fully paired prefix of
length $k(k-1)$. The staircase is empty for $k=1$. The rescaled occupied
sites on each runner are all integers at most $-k$, together with
$-k+2,-k+4,\ldots,k-2$. Hence each pair of blocks
\[
              (-k+2i,-k+2i+1),\qquad 0\le i<k,
\]
has counts $(2,0)$. At each pair move its runner-$1$ bead to the right block, creating a cup. This
uses $k$ letters and gives $k$ disjoint outer arcs. Shift the rightmost
endpoint $n-k^2$ times to the right through empty blocks. Take the same
tableau for $P$ and $Q$. Their identical matchings give $k$ active
circuits, each consisting of two parallel edges.

If $k=0$, there are no singletons, since otherwise the recording
matching has an outer arc. The two runner diagrams then coincide, so
$n$ is even. Conversely, for even $n$ a fully paired word of length $n$
in both tableaux realizes dimension zero. For instance, take both runner
diagrams to be a single row of length $n/2$. For $n\ge4$ every signed
class just constructed has an even part by Corollary~\ref{cor:count}.
\end{proof}

\begin{example}[Attaining dimension three]
For $n=10$, take $P=Q$ with quotient word
\[
       (1,0,3,2,-1,-2,\,-3,1,5,7).
\]
The first six letters build $(2,1)$ on both runners. The next three
create cups on $[-3,-2]$, $[-1,0]$ and $[1,2]$, and the last shift
changes $[1,2]$ to $[1,3]$. Thus the two matchings give three active
circuits. The eight shapes realize the largest possible cube in this rank.
\end{example}

\section{Recursive insertion and enumeration}\label{sec:branch}
\subsection{Branching for the smaller sign weight}

The recording components also admit a recursion under deletion of the largest
label. This gives a letter-by-letter insertion rule for $\Erel$ and computes
the multiplicity $m$ of Corollary~\ref{cor:count}. We continue to identify
rank-zero tableaux with their quotient words. In particular, specifying the
final shape and the last letter $q$ specifies the removable domino, by undoing
the jump to $q$.

For each domino shape $\lambda$ we construct a finite set of states
$\mathfrak C(\lambda)$, a map $\kappa_\lambda$ from the tableaux of shape
$\lambda$ to these states, and transitions
$\Delta_q:\mathfrak C(\mu)\to\mathfrak C(\mu+q)$ for legal additions.
Each state carries its shape. Start with
$\mathfrak C(\varnothing)=\{\ast\}$ and $\kappa_\varnothing(\varnothing)=\ast$.
For $|\lambda|=2n>0$ form a graph $H_\lambda$ with vertices
\[
 V_\lambda=\bigsqcup_{\mu+q=\lambda}\{q\}\times\mathfrak C(\mu).
\]
The vertex of a word $Uq$ is $(q,\kappa_\mu(U))$. For $n=1$ there are
no edges. For $n=2$ the only edge is at shape $(2,2)$, joining the
vertices of $01$ and $10$ by $F$.

For $n\ge3$, at $(q,C)$ trace back two transitions in all possible ways.
Thus take every triple $(E,r,s)$ with $E\in\mathfrak C(\nu)$,
$(\nu+r)+s=\mu$ and $\Delta_s(\Delta_r(E))=C$. Apply the rule of
Lemma~\ref{lem:quotient-growth} to the three letters, including its rotations
of spread two. For $K(r,s,q)=(r',s',q')$ join
\begin{equation}\label{eq:branch-edge}
 (q,C)\quad\text{and}\quad
 \bigl(q',\Delta_{s'}(\Delta_{r'}(E))\bigr).
\end{equation}
Discard loops and repeated edges. Both transitions on the right use smaller
shapes. Write $\pi_0$ for the set of connected components and put
\[
 \mathfrak C(\lambda)=\pi_0(H_\lambda),\qquad
 \Delta_q(C)=[(q,C)]_{H_\lambda},\qquad
 \kappa_\lambda(Uq)=\Delta_q(\kappa_\mu(U)).
\]
Only the two preceding levels of transitions enter the edge calculation.
There is no need to list the tableaux in a predecessor state.

\begin{theorem}[Two-level branching]\label{thm:branch}
For $Q,Q'$ of the same shape $\lambda$,
\[
 \kappa_\lambda(Q)=\kappa_\lambda(Q')
 \quad\Longleftrightarrow\quad Q\sim Q'
 \quad\Longleftrightarrow\quad \sigma(Q)=\sigma(Q').
\]
\end{theorem}
\begin{proof}
We prove the first equivalence and surjectivity by induction, starting
with the empty word. Every vertex $(q,C)$ is attained by appending $q$
to a word in state $C$. The words at that vertex are connected, since
every move on the prefix preserves its final shape and remains legal
with $q$ appended. Conversely, a move whose window ends before the last
letter stays at the same vertex by induction.

The remaining moves are $F$ at length two and $K_{n-2}$ at length
$n\ge3$. The latter gives \eqref{eq:branch-edge} by taking $E$ to be
the state before the final triple. Conversely, choose any word in state
$E$ and append $r,s,q$. The recording rule changes this suffix to
$r',s',q'$ legally and preserves the final shape. This proves that both
transitions in \eqref{eq:branch-edge} are defined and realizes the edge.
Thus contracting each connected vertex fibre gives exactly $H_\lambda$.
The last equivalence follows from Lemma~\ref{lem:coordinate}.
\end{proof}

Order the removable dominoes by increasing $q$. The \emph{reverse-corner
code} of a tableau lists these letters in decreasing label order.
For a component $C$, viewed as a set of vertices, define
\begin{equation}\label{eq:branch-min}
 N(C)=\min_{(q,D)\in C}\bigl(N(D)\,q\bigr),\qquad
 m(C)=\sum_{(q,D)\in C}m(D),\qquad
 N(\ast)=\varnothing,\quad m(\ast)=1 .
\end{equation}
Juxtaposition appends a letter and the minimum compares reverse-corner
codes lexicographically. The words at $(q,D)$ are exactly the words in
state $D$ extended by $q$. Their codes start with $q$ and continue with
the old codes. These disjoint sets prove by induction that $N(C)$ is the
unique least tableau in state $C$ and $m(C)=|\kappa_\lambda^{-1}(C)|$.
The orders defining $N$ and $\sigma$ may select different representatives.
By \eqref{eq:lift} and Theorem~\ref{thm:branch}, the pair
\[
       \bigl(P(x),N(\kappa_{\sh Q(x)}(Q(x)))\bigr)
\]
is a complete invariant of $\Erel$ on $W_n$. Each such pair with state $C$
occurs for exactly $m(C)$ words by bijectivity of $G$.

To update this pair, standardize each prefix $u$ by replacing absolute
values by their increasing ranks, retaining signs. Suppose the current
pair is $(P,N(C))$. For a new letter $t$ of fresh absolute value put
\[
 r=1+\#\{i:|u_i|<|t|\},\qquad \epsilon=\operatorname{sgn}(t).
\]
Increase each label of $P$ at least $r$ by one, then insert $\epsilon r$
by Section~\ref{sec:growth} to get $P'$. For $\sh(P')=\sh(P)+q$ the update is
\begin{equation}\label{eq:branch-update}
          (P,N(C))\longmapsto (P',N(\Delta_q(C))).
\end{equation}
Indeed, inserting an empty column at rank $r$ in the old growth array
repeats a boundary shape and leaves the recording chain unchanged.
The new row then appends precisely $q$ to this chain. The state $C$
is recoverable from its minimum. If only standardized tableaux are
stored, the input at each step must supply the sign and relative rank,
or one must also retain the set of absolute values already read.

\begin{example}[Inserting a new second-smallest value]
For $(1,-3,-2)$ the standardized prefix $(1,-2)$ has
$P=Q=(1,-1)$. The new rank is two. Change the label of the vertical
domino in $P$ from $2$ to $3$ and insert $-2$, bumping the old domino
to column two. Thus $P'=Q'=(1,-1,0)$.
The three recordings of shape $(2,2,2)$ form the path
\[
 (1,-1,0)\overset{K_1}{\longleftrightarrow}(0,1,-1)
 \overset{F}{\longleftrightarrow}(1,0,-1).
\]
The update returns $((1,-1,0),(1,0,-1))$ and the multiplicity is three.
\end{example}

\begin{example}[Why all histories are needed]\label{ex:branch}
At shape $(3,3,2,2)$ the runner orders require $0$ before both $2,-2$
and $1$ before $-1$. There are $\binom53\cdot2=20$ words.
Here are the vertices, the least word at each vertex, its fibre size,
and the vertex reached by applying $K_3$ to that least word.
\[
\begin{array}{c|rcc}
 &\text{least word}&\text{size}&K_3\\ \hline
 A&(0,2,1,-1,-2)&6&A\\
 B&(0,2,1,-2,-1)&6&C\\
 C&(0,2,-2,1,-1)&2&B\\
 D&(1,0,-1,-2,2)&6&A
\end{array}
\]
To check rows $A,B$, start at the displayed word and apply
$K_1,F,K_2,K_1$ successively. Applying $F$ instead of the last $K_1$
gives the sixth word. For $D$ use $F,K_1,K_2,F,K_1$.
At $C$ both $K_1$ and $K_2$ interchange the two words and $F$ is disabled.
This exhausts the words and separates $C$ from $B$, the only other
vertex with the same last letter. Testing only the minima would leave
$\{A,D\}$ and $\{B,C\}$ apart. The additional edge
\[
 (0,-2,1,2,-1)\overset{K_3}{\longleftrightarrow}(0,-2,1,-1,2)
\]
joins $B$ to $D$. There is one state, of multiplicity $20$.
\end{example}

\begin{example}[Two states of one shape]\label{ex:split}
Consider the insertion tableau with rows $1133/24/24$, where a slash
separates consecutive rows. Its quotient word is $(1,-1,3,0)$.
The eight recordings of shape $(4,2,2)$ are obtained by interleaving
$0$ with $(1,-1,3)$ or $(1,3,-1)$. The two words ending in $0$ are
exchanged by both $K_1$ and $K_2$, and neither admits $F$. For each
of the other last letters, $3$ or $-1$, the three prefixes form a path
under $F$ and $K_1$. The move
\[
 (0,1,-1,3)\overset{K_2}{\longleftrightarrow}(0,1,3,-1)
\]
joins the two paths. Thus the two minima are $(1,3,-1,0)$ and
$(1,3,0,-1)$, of multiplicities two and six. This distinction persists
even after the entire insertion tableau has been prescribed.
\end{example}

\subsection{Updating all four labels}
For a word of nonzero integers with distinct absolute values,
standardization means replacing the absolute values by their increasing
ranks and retaining signs. One may restore the actual absolute values on
the insertion tableau, leaving the recording labels unchanged.
This convention follows from the growth rule, since columns without a
mark simply repeat the preceding column of shapes. We write
$T\leftarrow_0 t$ for rank-zero insertion with these actual labels.
For ordinary insertion we keep the signed entries, including the initial
zero when present. The absolute alphabet is kept fixed in comparisons
of words. All the moves commute with increasing relabelling of absolute
values that preserves signs.

For a rank-zero tableau $T$ put
$\mathcal N(T)=N(\kappa_{\sh T}(T))$. For a pair of common shape define
\[
 \mathcal R(A,B)=(A_*,\mathcal N(B_*)),
\]
where the star uses the active circuits of $(A,B)$ as in
Section~\ref{sec:labels}. On the empty pair this is the identity.
In a pair with actual value labels, transport the labels on the first
tableau in increasing order.

\begin{theorem}[Insertion of a fresh letter]\label{thm:updates}
For an input $u$ the following four labels are complete for their
respective relations. Start at the empty word and append a letter $t$
of new absolute value.
\begin{enumerate}
\item For $\Brel$, insert $t$ by ordinary row insertion into $\RS(0u)$,
starting from the one-square tableau containing $0$.
\item For $\Wrel$, replace $T=\Sp_0(P(u))$ by
$\Sp_0(T\leftarrow_0 t)$. This specialization requires at most one
non-core open cycle.
\item For $\Erel$, update $(P(u),\mathcal N(Q(u)))$ by
\eqref{eq:branch-update}, restoring the value labels if necessary.
\item For $\Drel$, let $(A,B)=\mathcal R(G(u))$. Put
$A'=A\leftarrow_0 t$ and extend $B$ by the domino
$\sh(A')\setminus\sh(A)$ carrying the next time label, to obtain $B'$.
Return $\mathcal R(A',B')$.
\end{enumerate}
For type $D_n$ the last rule applies to all prefixes, with even parity
required only of the final input. In the last two cases, applying
$\sigma$ to the returned recording representative recovers the precise
label of Theorem~\ref{thm:main}.
\end{theorem}
\begin{proof}
Completeness follows from Proposition~\ref{prop:plus},
Theorem~\ref{thm:wall-input}, \eqref{eq:lift} and
Theorems~\ref{thm:m3} and~\ref{thm:branch}. Each elementary move remains
valid at the same positions after a common letter of fresh absolute value
is appended. Thus all four equivalences are preserved by this extension.
Ordinary insertion (Section~\ref{sec:ordinary}) gives the first update, and the third was proved
in deriving \eqref{eq:branch-update}.

For the second update choose a word $y$ on the same absolute alphabet
with insertion tableau $T$ by using the standardized diagonal pair
$(T,T)$ and restoring values. By Theorem~\ref{thm:wall-input}, since $T$ is special, $y\mathrel{\Wrel}u$.
Hence $yt\mathrel{\Wrel}ut$, and $P(yt)=T\leftarrow_0 t$.
A special shape has no removable square with both indices odd by the
row-pair criterion. An old square that was not removable cannot become
removable when the shape grows. Only one square of the added domino can
have both indices odd. By the specialization rule of
Section~\ref{sec:wall}, if this square exists and is removable, move
through its cycle. Otherwise the tableau is already special.

Finally the inverse image of $(A,B)$ under $G$, with the same convention
on values, is $\Drel$-equivalent to $u$. Indeed canonical orientation
stays in that class by Proposition~\ref{prop:product}, and taking
$\mathcal N$ at fixed insertion tableau stays within one $\Erel$-class.
Appending $t$ to this representative gives precisely $(A',B')$ by
growth. Applying $\mathcal R$ using the circuits of the new pair gives
the asserted label. This argument uses the full signed class, so the
parity of the representative is immaterial. Theorem~\ref{thm:branch}
shows that $\sigma(\mathcal N(T))=\sigma(T)$ for every recording
tableau $T$, proving the statement about representatives.
\end{proof}

\begin{example}[Parity of a representative]
For $u=(-1,-2,-3,-4)$ both quotient words are $(0,-2,-4,-6)$.
The two terminal singletons are at $-4$ and $0$. They form an active
circuit, with color one at $-4$. Reversing it changes both words to
$(1,-1,-3,-5)$. In the hook $(2,1,1,1,1,1,1)$ the top right square forces a horizontal
first domino and the remaining column forces all later steps.
The resulting pair represents $(1,-2,-3,-4)$. Thus an even input
can have an odd representative. To test membership in $W_n^+$
during insertion one can keep the parity of the input separately.
\end{example}

\begin{corollary}[Special shapes along prefixes]\label{cor:specialgrowth}
In the wall update the new special shape is obtained from the old
special shape by adding one domino. The chain of special shapes of
successive prefixes is obtained from $Q(u)$ by retaining the label
at each odd-content square and pairing it inside its own $2$ by $2$
box, with boxes starting in odd rows and odd columns. Within each
box pair the earlier fixed label with the northwest square and the
later one, if present, with the southeast square.
\end{corollary}
\begin{proof}
A special diagram has neither a removable square with two odd indices
nor an addable square with two even indices, by the row-pair criterion.
In each box the northeast and southwest squares have odd content.
If neither is present, the box must be empty, since its northwest
square could otherwise be removed. If both are present, the box is
full, since its southeast square could otherwise be added. If one
is present, it is accompanied by just the northwest square.
Thus the occupied fixed squares determine the special shape.
Specialization preserves these squares. On passing to the next prefix
one new fixed square is added, at the location given by the ordinary
rank-zero recording chain. Only its box changes, from empty to one
domino or from one domino to a full box. This proves both statements.
\end{proof}

\begin{example}[One cycle of unbounded length]\label{ex:longcycle}
Fix $k\ge2$. In shape $(2k-1,2k-1)$ place a vertical $1$ in the
first column. Fill the remaining positions by horizontal dominoes
$2,\ldots,k$ above and $k+2,\ldots,2k$ below, using actual value
labels. The tableau is special. Inserting $+(k+1)$ extends the top
row by two squares, since all the larger dominoes are restored
disjointly. The new corner $(1,2k+1)$ has both indices odd.

In the direction table of Section~\ref{sec:wall}, the top labels
$j=k+1,\ldots,3$ compare with $k+j-1>j$ and move their variable
squares west. Label $2$ compares with $1$ and moves south. The lower
label $k+1+i$ compares with $i+2$ and moves east for $1\le i\le k-1$.
The cycle from the new corner to $(2,2k)$ is therefore
\[
 k+1,k,\ldots,2,k+2,k+3,\ldots,2k
\]
of length $2k-1$. The result has shape $(2k,2k)$. For $k=2$ the
whole update, with the fixed squares of the changing dominoes in color, is
\[
 \begin{array}{ccccc}1&2&2\\1&4&4\end{array}
 \ \xrightarrow{\ +3\ }\
 \begin{array}{ccccc}1&\textcolor{tealpath}{2}&2&\textcolor{tealpath}{3}&3\\
 1&4&\textcolor{tealpath}{4}\end{array}
 \ \xrightarrow{\ \Sp_0\ }\
 \begin{array}{cccc}1&\textcolor{tealpath}{2}&3&\textcolor{tealpath}{3}\\
 1&2&\textcolor{tealpath}{4}&4\end{array}.
\]
\end{example}

\subsection{The distribution from the branching states}
If $\mu+q=\lambda$, let $h_\lambda(q)$ be one for a vertical last
domino and zero for a horizontal one. For a state $C\in\mathfrak C(\lambda)$
define
\begin{equation}\label{eq:recpoly}
 H_\ast(t)=1,\qquad
 H_C(t)=\sum_{(q,D)\in C} t^{h_\lambda(q)} H_D(t)
 \qquad(\lambda\ne\varnothing).
\end{equation}
\begin{corollary}\label{cor:recpoly}
Suppose a full signed class $X$ has label $(P_*,N(C))$ under
$\mathcal R$ and $k$ active circuits. Then
\[
 \sum_{x\in X}t^{2\negnum(x)}
    =(1+t^2)^k t^{v(P_*)}H_C(t).
\]
In type $D_n$ retaining the terms of degree divisible by four counts
the even inputs by twice their number of negative letters.
\end{corollary}
\begin{proof}
Partitioning by the last domino as in \eqref{eq:branch-min} gives
$H_C(t)=\sum_{\kappa_\lambda(Q)=C}t^{v(Q)}$.
The oriented fibre consists of all these $Q$ paired with $P_*$.
Equation~\eqref{eq:spin} gives its polynomial, and
Theorem~\ref{thm:negative} supplies the remaining factor.
\end{proof}

\section{Rectangles and incidence in type \texorpdfstring{$B$}{B}}\label{sec:fold}
The smaller sign weight uses the rank-zero recording graph. To treat
the chambers together, we first realize both recording graphs on
ordinary tableaux. In this section the input is the group element
$w$ itself. Thus moves on positions of $w$ give the right graph, and
we use inversion for the left graph. Use $r=0$ for $b<a$ and $r=1$
for $b>a$.

\subsection{Operations on self-evacuating tableaux}
For $\lambda$ of size $2n+r$ and $V\in\SE(\lambda)$ use the
elementary dual equivalences $D_j$ of Section~\ref{sec:ordinary}.
An ordinary Knuth operation on a monotone triple is taken to be the
identity. For $1\le i\le n-2$ take the operation
\begin{equation}\label{eq:foldK}
                   V\longmapsto D_{n-i}D_{n+r+i+1}V.
\end{equation}
For $n\ge2$ use one further partial operation. Its value is the common
output in the appropriate row, and it is defined exactly when the
displayed test holds.
\begin{equation}\label{eq:foldboundary}
 \begin{array}{cll}
 \toprule
 r&\text{Test}&\text{Move on the signed word}\\
 \midrule
 0&D_nV=D_{n+1}V\ne V & F\\
 1&D_nD_{n+2}V=D_{n+2}D_nV\ne V & \Sw\\
 \bottomrule
 \end{array}
\end{equation}

\begin{lemma}[The central tests]\label{lem:central}
The operations \eqref{eq:foldK} and \eqref{eq:foldboundary} preserve
$\SE(\lambda)$. For every choice of $U\in\SE(\lambda)$ they give
exactly the indicated word moves on the inverse image of $(U,V)$
under the ordinary correspondence of Section~\ref{sec:pre-fold},
leaving $U$ fixed. In particular both the domain and the value of
each recording operation are independent of $U$.
\end{lemma}
\begin{proof}
Every intermediate ordinary Knuth operation preserves $U$ and acts on
the recording tableau by the corresponding $D_j$. Consequently at fixed
$U$ two outputs agree on recording tableaux exactly when they agree on
ordinary words, even if intermediate words lack the reverse-complement
symmetry. In $\iota_r(w)$ the triple beginning at signed position $i$
has centre $n+r+i+1$. Its reversed, negated triple has centre $n-i$.
The triples are disjoint. Knuth operations commute with reversing and
negating a triple, so the two simultaneous changes give precisely the
lift of $K_i$.

Write $x=w_1$ and $y=w_2$. At rank zero the central four letters are
$-y,-x,x,y$. If $|x|>|y|$, both Knuth operations on the overlapping
triples exchange $-x$ and $x$, since $-y$ and $y$ lie strictly between
them. If $|x|<|y|$, neither can exchange the middle pair. The only
other possible exchanges use different outer pairs and cannot give
equal nonidentity outputs.

At rank one the five letters are $-y,-x,0,x,y$. For $xy<0$ the
two operations interchange the two nonzero letters on their respective
sides of $0$ in either order. For $xy>0$ and $|x|<|y|$ both triples
are monotone. In the remaining case the first operation moves $0$
one place to its own side, beyond the reach of the other operation.
The two orders put $0$ in different positions. This proves both tests.
All accepted outputs are lifts of signed words, so their recording
tableaux are fixed by evacuation.
\end{proof}

\begin{example}[Central operations in $W_2$]
With the original signed alphabets the two changes are
\[
 \begin{array}{ccl}
 \iota_0(2,1)&=(-1,-2,2,1)&\longmapsto(-1,2,-2,1),\\
 \iota_1(1,-2)&=(2,-1,0,1,-2)&\longmapsto(-1,2,0,-2,1).
 \end{array}
\]
In the first line either triple realizes the change. In the second
line both triples must act. The recording test matters because the
position of the exchanged pair need not follow from the recording
tableau alone. For instance, $132$ and $231$ have the same ordinary
recording tableau, but their Knuth partners are $312$ and $213$.
\end{example}

Join distinct outputs and inputs by undirected edges and transport
this graph by $\Phi_r$ to $\SDT_r(\lambda)$. Denote the resulting
graph by $\Gamma_r(\lambda)$ and call its components \emph{sectors}.
Write $[T]_r$ for the sector of $T$. By \eqref{eq:foldbridge} and
Lemma~\ref{lem:central}, the graph $\Gamma_0(\lambda)$ is the
recording graph of Section~\ref{sec:rec} at shape $\lambda$.
In particular its sectors are the states of Theorem~\ref{thm:branch}.

At rank one the boundary operation replaces the first two steps
\[
 (1)\subset(3)\subset(3,1,1)
 \quad\longleftrightarrow\quad
 (1)\subset(1,1,1)\subset(3,1,1).
\]
Indeed the two additions from opposite signs occupy disjoint parts
of the first row and first column. Equal signs give $(5)$ or $(3,2)$
for two positive letters and their transposes for two negative letters,
according to the order of absolute values. All later shapes stay fixed
because the same lift preserves the insertion tableau for every
prefix of length at least two, after standardizing its absolute
values with signs retained.

\subsection{The two coordinates}
Call a component for the union of the left and right bidirectional
edges a joint component. Let $d_r(\lambda)=|\SDT_r(\lambda)|$ and
$c_r(\lambda)$ be the number of sectors.
\begin{theorem}[Rectangular decomposition]\label{thm:rectangles}
In the chamber of rank $r$ the map $G_r$ gives a bijection
\[
 W_n\longrightarrow
 \bigsqcup_{\lambda\vdash 2n+r}\ \bigsqcup_{C,D\ \mathrm{sectors\ of}\ \Gamma_r(\lambda)}
       C\times D.
\]
The joint components are exactly the rectangles $C\times D$.
In such a rectangle the left molecules are $C\times\{Q\}$ and the
right molecules are $\{P\}\times D$. Every left molecule meets every
right molecule there once, giving the complete bipartite incidence
graph $K_{|D|,|C|}$. Inversion exchanges the rectangles indexed by
$(C,D)$ and $(D,C)$. The numbers of left molecules and joint
components are respectively
\[
       \sum_{\lambda\vdash 2n+r}d_r(\lambda)c_r(\lambda),
       \qquad
       \sum_{\lambda\vdash 2n+r}c_r(\lambda)^2 .
\]
\end{theorem}
\begin{proof}
Partition both factors of the image of $G_r$ by their sectors.
At fixed insertion tableau the right moves give every edge of
the recording graph in that rank by Lemma~\ref{lem:central} and
Proposition~\ref{prop:graph}. Inversion exchanges the factors and
gives the left moves at any fixed recording tableau. Paths in the
two factors can therefore be followed independently. Each prescribed
pair of coordinates gives one word. Counting a sector together with
a recording tableau, or an ordered pair of sectors, gives the formulas.
\end{proof}

At rank zero the two counts of tableau data satisfy
\[
 d_0(\lambda)=\sum_M|\mathcal W_{\lambda,M}|,\qquad
 c_0(\lambda)=\sum_M d_{\lambda,M}
\]
by Corollary~\ref{cor:count}. In the notation of
Theorem~\ref{thm:main}, $(P(w^{-1}),\sigma(Q(w^{-1})))$ is
$(Q(w),\sigma(P(w)))$.

\begin{corollary}[Splitting a left cell]\label{cor:halves}
For $r=0,1$ and $b/a=(2r+1)/2$, a left cell with recording tableau
of shape $\lambda$ contains exactly $c_r(\lambda)$ left molecules.
Their sizes are the sizes of the sectors of $\Gamma_r(\lambda)$,
each sector counted once.
\end{corollary}
\begin{proof}
By \cite[Theorem~3.14]{BonnafeGeckIancuLam2010}, as recalled in Section~\ref{sec:pre-fold}, the cell consists of all pairs
with prescribed $Q^r$. Apply Theorem~\ref{thm:rectangles} to the
first coordinate.
\end{proof}

For example, at rank zero the shape $(4,2,2)$ of
Example~\ref{ex:split} contributes $8\cdot2=16$ left molecules and
four rectangles, of sizes $4,12,12,36$. At $a=2b$ each of the eight
left cells of this shape splits into molecules of sizes two and six.

At rank one the left label
$([P^1(w)]_1,Q^1(w))$ gives the same equivalence as
$\RS(0w^{-1})$ by Proposition~\ref{prop:plus}. A single insertion
tableau on the inverse word can again lose information. For example,
$(1,-3,-2)$ and $(3,1,-2)$ both give $P^1=011/23/23$ by the growth
rules, but their signed alphabets differ. They cannot be connected
by $K,\Sw$.

On the wall the corresponding decomposition uses the fibres of
$\Sp_0$ on tableaux of $n$ dominoes. For such fibres $C,D$ put
$C_\lambda=\{T\in C:\sh(T)=\lambda\}$ and define $D_\lambda$
likewise. Then
\[
 W_n\ \xrightarrow{\ G_0\ }\
 \bigsqcup_{C,D}\ \bigsqcup_{\lambda\vdash 2n}
 C_\lambda\times D_\lambda .
\]
By Theorem~\ref{thm:wall-input}, $D$ specifies the left cell and
$C$ the right cell. Their intersection has size
$\sum_\lambda |C_\lambda|\,|D_\lambda|$. In fact this counts the
shapes common to the two fibres. Starting from a fixed tableau, the
squares lost from its shape determine exactly which non-core open
cycles were moved through, by Section~\ref{sec:wall}. Thus each
fibre contains at most one tableau of a given shape. It can contain
several shapes, which explains the equal-shape restriction.

\subsection{The weighted incidence graph}
Use the direct word $w$ as above. Write $L_r(C,Q)$ for the left
molecule with $P^r(w)\in C$ and $Q^r(w)=Q$, where $Q$ has the shape
of the sector $C$. Take as the two sets of vertices the labels
$(C,Q)$ at rank zero and $(D,R)$ at rank one. Define
\begin{equation}\label{eq:incweight}
 m((C,Q),(D,R))=
 \#\{P\in C:\MMT(P,Q)\in D\times\{R\}\}.
\end{equation}
Keep the edges of positive weight. Give the two sides the respective
tableau labels
\begin{equation}\label{eq:inclabel}
             \Sp_0(Q),\qquad \Sp_0(\tau(R)).
\end{equation}
\begin{theorem}[Incidence across the wall]\label{thm:incidence}
The weights in \eqref{eq:incweight} are the intersection sizes of the
two left molecules. Their sums at the two vertices are $|C|$ and $|D|$,
respectively. Two vertices are in the same connected component exactly
when their labels in \eqref{eq:inclabel} agree. Each component gives one
wall molecule, hence one equal-parameter left cell, and the total weight
of the component is the size of this cell.
\end{theorem}
\begin{proof}
Each $P\in C$ gives one element $w=G_0^{-1}(P,Q)$. Changing rank on
the pair gives $G_1(w)$, proving the intersection formula. Summing
over the partition on the opposite side gives the weighted degrees.

Each word determines the edge containing it in the two partitions,
with all words in one intersection counted by its weight. Two such
edges sharing a vertex correspond to words equivalent in that chamber.
Thus a path gives a chain in the join of the two equivalences, and
conversely a chain gives a walk through incident edges. There are no
isolated vertices. Proposition~\ref{prop:graph} identifies the join
with the wall, and summing over its disjoint intersections counts
each element once.

Finally a rank-zero vertex has wall label $\Sp_0(Q)$ by inversion
and Theorem~\ref{thm:wall-input}. For a rank-one vertex put
$z=G_1^{-1}(R,R)$. Every member $w$ satisfies $Q^1(w)=Q^1(z)$.
By \cite[Theorem~3.6]{PietrahoCells2008} and Section~\ref{sec:pre-fold} this gives
\[
   \Sp_0(Q^0(w))=\Sp_0(Q^0(z))=\Sp_0(\tau(R)).
\]
This uses the diagonal pair only to identify the wall label.
The weight in \eqref{eq:incweight} uses the entire pair.
\end{proof}

\begin{example}[A weighted path]\label{ex:weighted}
The following inverse words form a whole wall class. Above each
arrow is the move, and the rows below give the two chamber labels.
\[
\begin{array}{ccccccccc}
 (2,3,1)&\overset{K_1}{\longleftrightarrow}&(2,1,3)&
 \overset{F}{\longleftrightarrow}&(-2,1,3)&
 \overset{\Sw}{\longleftrightarrow}&(1,-2,3)&
 \overset{K_1}{\longleftrightarrow}&(1,3,-2)\\
 A&&A&&A&&B&&B\\
 U&&U&&V&&V&&V
\end{array}
\]
Indeed these are all available moves at the five words, as one sees
by testing the single triple and the first pair. For $x=w^{-1}$ the
rank-zero insertion tableaux $P(x)$ are $A=1133/22$ and $B=1133/2/2$.
Here $P(x)$ distinguishes the two molecules for $b<a$ because the displayed paths with $K_1,F$ connect
all occurrences of each value. Moving through label $2$ in $B$ gives
$A$. For $b>a$ the tableaux $\RS(0x)$ are $U=(0,1,3)/(2)$ and
$V=(-2,1,3)/(0)$. The matrix and the graph of intersections are
\[
\begin{array}{c|cc}
 &U&V\\ \hline
 A&2&1\\
 B&0&2
\end{array}
\qquad\qquad
\begin{tikzpicture}[baseline=-2pt,every node/.style={font=\small}]
\foreach \name/\pos in {A/1.7,B/5.1}
 \node[draw=tealpath,fill=tealpath!7,circle,minimum size=7mm] (\name) at (\pos,0) {$\name$};
\foreach \name/\pos in {U/0,V/3.4}
 \node[draw=rustpath,fill=rustpath!7,rectangle,minimum size=7mm] (\name) at (\pos,0) {$\name$};
\foreach \p/\q/\weight in {U/A/2,A/V/1,V/B/2}
 \draw[thick,ink] (\p) -- node[above] {$\weight$} (\q);
\end{tikzpicture}
\]
All four vertices have wall label $A$, yet $B$ and $U$ are not adjacent.
The component has total weight five. The same example shows the role
of pairs in changing rank. The involution $(1,-2,3)$ has rank-one
insertion tableau $R=01133/2/2$, so $\tau(R)=B$. The word $(-2,1,3)$
has that same rank-one insertion tableau and rank-zero insertion
tableau $A$.
\end{example}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Proposition~\ref{prop:graph} gives the word relations. Proposition~\ref{prop:plus} and
Theorem~\ref{thm:wall-input} give the two tests for $b\ge a$. For $b<a$,
equation~\eqref{eq:lift} and Lemma~\ref{lem:coordinate} give the label $(P,\sigma(Q))$, and
Theorem~\ref{thm:m2} gives the intersection formula. Theorem~\ref{thm:m3} gives the type $D$
label. Proposition~\ref{prop:product} gives the cube, and
Corollary~\ref{cor:count} gives the sizes. Theorems~\ref{thm:negative}
and~\ref{thm:dimension} give the distribution and the possible dimensions.
Theorem~\ref{thm:updates} gives the recursive labels.
Theorems~\ref{thm:rectangles} and~\ref{thm:incidence} prove the two
claims about the open chambers.
\end{proof}

\section*{Disclosure}
The author used OpenAI ChatGPT and Codex for literature searches,
proof drafting and editorial assistance and takes responsibility
for the mathematical content and the final text.

\end{document}